\documentclass[11pt]{article}
\usepackage[hmargin=0.92in,vmargin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,microtype,placeins}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Linear-Time Unrooted Binary (1,2)-Phylogeny and a Trichotomy for Constrained Persistent Phylogeny},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\cols}{\mathcal{F}}
\newcommand{\req}{\mathcal{Q}}
\newcommand{\hier}{\mathcal{H}}
\newcommand{\close}{\operatorname{SplitClose}}
\newcommand{\NP}{\mathbf{NP}}
\newcommand{\PT}{\mathbf{P}}
\newcommand{\sat}{3-SAT}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\kb}{k_{\mathrm{both}}}
\newcommand{\drow}{\Delta_{\mathrm{row}}}
\newcommand{\bits}{\mathsf{xor}}

\title{Linear-Time Unrooted Binary \mbox{(1,2)-Phylogeny}\\
and a Trichotomy for Constrained Persistent Phylogeny}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 13, 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic linear-time algorithm for unrooted binary
$(1,2)$-phylogeny. Each character has at most one connected region of
ones and at most two regions of zeros. We then consider rooted trees in
which each character can be gained once and lost once. Adding an
all-zero observation to the input lets the unrooted algorithm order
the rows so that each support occupies at most two intervals. This
order yields linear-time algorithms for two kinds of constraints
on observed zeros. In one problem the path to each specified zero
must avoid the gain of its character. In the other it must contain
the loss.
All three algorithms construct trees and attain the worst-case decision
bound $\Theta(nm)$ for an $n\times m$ matrix stored one cell per word.
Allowing both types of constraints makes recognition $\NP$-complete
even with one specified zero in every column and at most one in
each row. For mixed constraints we obtain single-exponential algorithms in the number of
rows, the number of columns, the maximum support size and the treewidth
of the support incidence graph, separately. Under the Exponential Time
Hypothesis each dependence is optimal up to constants in the exponent.
\end{abstract}

\section{Introduction and main results}

An observed zero can have two histories. A character may never have
been acquired on the path to the observation, or it may have been
acquired and then lost. A single observation might resolve this
ambiguity for one character but leave it open for another. How much
does knowing the histories of selected zeros change the difficulty
of fitting all characters to one tree?

Let $U$ be the row set of an $n\times m$ binary matrix with column
list $\cols$. Write $S_i$ for the support of column $i$ and
$Z_i=U\setminus S_i$ for its zero set. A tree carries the rows by a
map from $U$ to its vertices. Placements may be internal or coincident.
Rows and columns may repeat. An optional list $\req$ of $q$ dense
vectors prescribes edge splits in the unrooted problem and descendant
row sets (clades) in the rooted problem. These must be displayed
before contraction of edges carrying no change. We count repeats
in $q$ and allow the list to be streamed. Unless specified, $q=0$.
Put
\[
  N=n+m+2,\qquad h=\min(n,m).
\]
Logarithms are binary. The dense algorithms use a deterministic word
RAM with one addressable word per cell and $w=\Theta(\log N)$ bits per
word, sufficient for polynomial indices and counts. They use array
access, integer arithmetic, comparisons, shifts and Boolean operations.
No operation on an arbitrary row set has unit cost. A stream can end
with a delimiter, without an index into the whole list.

\paragraph{The unrooted problem.}
Label every vertex of a nonempty finite tree by a binary vector of
length $m$, agreeing with the observations at their placements.
In each coordinate the vertices labeled one must induce at most one
connected component and those labeled zero at most two. An absent
state has zero components. There is no prescribed root or outgroup.

\begin{theorem}[Unrooted recognition]\label{thm:unrooted}
Recognition and tree construction take deterministic time and working
space, respectively,
\[
  O((n+1)(m+q+1)),\qquad O((n+1)(m+1+\min(n,q)))\ \text{words}.
\]
After contraction there are $e\le\min\{\max(0,2n-3),2m\}$ edges.
A compact tree with all placements uses $O(n+m+1)$ words.
Expanding all vertex labels costs $O((e+1)(m+1))$ time and space.
For $n,m\ge7$ even decision without prescriptions requires at least
$(n-4)(m-6)$ cell probes in the deterministic worst case. Thus the
dense bound is tight, $\Theta(nm)$. When each column is given by the
indices of its three zeros, with no prescriptions, a covering matching and compact tree
can be found or infeasibility certified in $O(n+m)$ time and space.
\end{theorem}

This answers the $(1,2)$ question of Goldberg, Goldberg, Phillips,
Sweedyk and Warnow~\cite[Section~7(iii)]{goldberg} in their general
model with arbitrary ancestral vectors. We assign the tighter bound
to state one. Their symmetric $(2,2)$ problem and the variant restricting
ancestral vectors to observed species are outside our scope.

\paragraph{The directed problem.}
Start at an all-zero root. In the entire tree each character has at
most one gain $0\to1$ and at most one loss $1\to2$, with the loss
below its gain. States are inherited between events. Only state~1
is observed as one. For each column the input gives pairwise disjoint
sets $S_i,P_i,F_i$. A \emph{post-loss pin} in $P_i$ requires state~2
and a \emph{pre-gain pin} in $F_i$ requires state~0. All remaining
zeros are free to take either state, even when $S_i$ is empty.
A pin restriction is \emph{one-sided} if the same type suffices
throughout the matrix.

\begin{theorem}[Directed trichotomy]\label{thm:directed}
With only pre-gain pins allowed, or only post-loss pins allowed,
recognition for $n,m\ge1$ takes deterministic
\[
           O(nm+nq)
           \quad\text{time and}\quad O(nm)\ \text{working words}.
\]
The algorithm returns the zero root, at most $2m$ single-event edges
and all placements. Even with $q=0$, both problems need $\Omega(nm)$ cell probes
for $n\ge3$, $m\ge2$.

Allowing both pin types gives $\NP$-completeness on arbitrary branching
trees under each of two promises. All supports are nonempty, and
\begin{enumerate}[label=\textup{(\roman*)}]
\item $|F_i|+|P_i|=1$ in every column and every row has at most one pin, or
\item $|F_i|=|P_i|=1$ in every column.
\end{enumerate}
Under the Exponential Time Hypothesis \textup{(ETH)}, neither promise admits
$2^{o(n)}$, $2^{o(m)}$ or $2^{o(n+m)}$ time even up to polynomial factors.
\end{theorem}

The promises are disjoint for $m\ge1$. In (i) the pin edges form a
matching saturating the columns. In particular, hardness persists
even when no column mixes the two types. In (ii) every column does.

\paragraph{Minimal obstructions.}
Order dimensions coordinatewise. Call an infeasible matrix \emph{strictly
minimal} if deleting any one row, deleting any one column or relaxing
any one pin to a free zero gives a feasible matrix.

\begin{theorem}[Obstructions]\label{thm:obstructions}
Without prescriptions the Pareto-minimal infeasible dimensions and the
numbers of strictly minimal unordered column sets on labeled rows are
\[
\begin{array}{lcc}
 & (n,m) & \text{number}\\
\text{pre-gain only} &(3,2)&3\\
\text{post-loss only} &(3,2)&6\\
\text{unrooted} &(5,4),\ (7,3)&15,\ 840 .
\end{array}
\]
At each listed minimum in its language the strictly minimal sets
form a single orbit under row and column permutations. Each language also has strictly minimal
obstructions of unbounded size. The unpinned cycle matrices $C_s$,
$s\ge5$, are common examples. No finite forbidden-submatrix list
suffices, even with pin relaxation.
\end{theorem}

\paragraph{Parameters of mixed instances.}
For $X\in\{P,F\}$ write $k_X,p_X,r_X$ for the numbers of columns, cells
and rows, respectively, bearing pins of type $X$. Let $\kb$ count
columns bearing both types and $\drow$ be the maximum number of pins
in one row. Write $s=\max_i|S_i|$ (zero for an empty list).
The \emph{support incidence graph} has the rows and columns as its
two vertex classes and an edge for every one. The \emph{nonfree
incidence graph} also includes the pins. In incidence bounds $w$
denotes treewidth, separate from the word length. All parameters are
measured before simplification.

\begin{theorem}[Mixed constraints]\label{thm:atlas}
Without prescriptions, mixed directed persistence admits deterministic
constructive algorithms with the following separate time bounds.
\[
 O(3^n N^3),\qquad O(2^m N^{12}),\qquad
 O(3^{s+1}N^{11}),\qquad 2^{O(w)}N^{O(1)}.
\]
The column algorithm uses $O(N^5)$ words. If the support incidence
graph excludes $K_{b,b}$, time $O(99^b N^{15})$ suffices. Each of
$k_P,k_F,p_P,p_F$, taken separately as $k$, gives time
$2^{O(k\log(k+2))}N^{O(1)}$.

Under either promise of Theorem~\ref{thm:directed},
ETH excludes $2^{o(x)}N^{O(1)}$ time separately for
\[
         x\in\{s,k_P,k_F,p_P,p_F,r_P,r_F,w\}
\]
with either incidence convention.
\end{theorem}

Thus the exponential dependence on $n,m,s$ and $w$ is necessary
up to constants in the exponent. In particular the treewidth bound
requires no decomposition as input. Fixing $s$ gives polynomial time
even if the support sizes are required to equal $s$. Table~\ref{tab:atlas}
also records what happens for fixed pin counts. The cases of two
rows carrying pins of a given type remain open here.

\paragraph{Relation to previous work.}
Generalized character compatibility allows a set of states at each
observation~\cite{benham1995cpm,benham}. For the character chain
$0\to1\to2$, Ma\v{n}uch, Patterson and Gupta distinguish a phylogeny
consisting of one branch, a path with the root allowed in its interior,
and an arbitrary rooted tree~\cite{manuch2009,manuch2011}.
In Patterson's classification~\cite[Table~5.1]{patterson2012} the
unpinned problem is Case~5(c) and pre-gain, post-loss and mixed pins in
Theorem~\ref{thm:directed} give Cases~6(c), 8(c) and~9(c), all marked
unresolved there. For arbitrary trees we can always prepend a stem
from the all-zero vector to a given root vector. Each transition on
that stem precedes all observations and cannot recur below the old root.

The distinction between the character chain and the shape of the
phylogeny matters. For the four domains of Case~9, the
Benham--Kannan--Warnow case~\cite{benham1995cpm}, recognition is
polynomial on one branch~\cite{manuch2009} and $\NP$-complete on
a path~\cite{manuch2011}. Hardness under a path restriction alone
gives no conclusion for arbitrary trees, where a branch can separate
observations that would otherwise constrain the same order. An earlier
hardness result for arbitrary trees uses $\{1\},\{0,2\}$ and the
full wildcard $\{0,1,2\}$~\cite{benham}. Neither promise in
Theorem~\ref{thm:directed} permits a wildcard.

Forbidding persistence at a zero removes state~2 from its domain.
Thus Case~6(c) is precisely constrained persistent perfect phylogeny
(CP-PP) as studied by Bonizzoni, Carrieri, Della Vedova and
Trucco~\cite{bonizzoni2014}. They gave a polynomial algorithm when
the conflict graph is edgeless (no pair of columns exhibits all four
binary patterns) and a fixed-parameter algorithm in $m$.
Theorem~\ref{thm:directed} removes the conflict restriction and
also handles the opposite choice of pin.

With no pins one obtains rooted persistent or 1-Dollo phylogeny.
Approaches include paired-column completion~\cite{bonizzoni2012},
colored graphs~\cite{bonizzoni2017}, galled trees and integer
programming~\cite{gusfield}, and Dolphyin~\cite{dolphyin}.
Bonizzoni, Della Vedova, Soto Gomez and Trucco gave a polynomial
algorithm for maximal graphs, where character supports are
incomparable~\cite{bonizzoni2025nc}, and proposed one for general
unpinned inputs~\cite{bonizzoni2025arx}. Our starting point is the
extension argument by laminar closure for unpinned clades in Peng
and Wu~\cite[Theorem~4]{peng2026dollo}. We prove the extensions
needed here directly.

For binary perfect phylogeny, linear time is classical~\cite{gusfield1991}.
Allowing a second zero region changes what one has to find. The input
no longer specifies the edge splits, even for a single nonconstant
character. For zero triples the criterion becomes a pairing strategy
for Breaker on a $3$-uniform hypergraph~\cite{csernenszky,hegyhati}.
We exploit the structure of all covering pairings to obtain a direct
linear algorithm.

\paragraph{Proof overview.}
A cut with both states on both sides fixes the two zero regions.
Section~\ref{sec:splits} proves that closure under this rule detects
every obstruction to extending a feasible matrix by prescribed cuts.
The difficulty is to find a good cut cheaply. In Section~\ref{sec:linear}
intersections of crossing zero sets yield at most three choices.
A chain of such intersections survives successive refinements,
and doubling the work allowed for a trial bounds the cost of failures.

The directed extension argument in Section~\ref{sec:directed}
depends on the pin direction. For pre-gain pins a common ancestor
can represent a block of rows. For post-loss pins we must preserve
losses on the way to these rows. Once extension is available, an
unpinned tree from Theorem~\ref{thm:unrooted} gives the same short
interval description in both cases. Pins themselves need not form
intervals. Counting the components they reach avoids scanning every
pin after each refinement.

With both types of pins even four rows can defeat extension.
Section~\ref{sec:mixed} encodes a truth assignment on one root path.
Section~\ref{sec:atlas} finds a useful restriction on branching.
Unless two intersecting maximal supports cover the rows, choosing
a maximal support for a spanning gain forces the gains of its
maximal neighbors into a chain. A row belonging only to the chosen
support then bounds the number of trials requiring recursion.
Appendices~\ref{app:sparse} and~\ref{sec:examples} give the sparse
algorithm and the obstruction proofs. Appendices~\ref{app:orders}
and~\ref{app:bounds} give the order and incidence algorithms, and
Appendix~\ref{sec:checks} describes the finite checks.

\section{Splits, four-crossing, and local decomposition}\label{sec:splits}

Write $[D]$ for the unordered split $D\mid U\setminus D$. Both parts
are called sides. Include the formal split $[\varnothing]=[U]$ freely.
Two splits are \emph{compatible} if at least one of the four intersections
of their sides is empty. A system is compatible if its splits are
pairwise compatible. Repetitions have no effect.

For prescribed splits $\req$, write $\Psi(\cols,\req)$ if a compatible
system contains $\req$ and has, for each column, two sides $X_i,Y_i$
satisfying
\begin{equation}\label{eq:parts}
             Z_i=X_i\mathbin{\dot\cup}Y_i .
\end{equation}
Either side may be empty. Prescriptions apply to the system before
discarding edges unused by the characters. A tree \emph{displays} a
nonformal split if the components obtained by cutting one edge carry
its two sides.

We use the existence direction of Buneman's splits-equivalence
theorem~\cite[Chapter~3]{semplesteel}. The short proof fixes the
orientation convention and allows coincident and internal placements.

\begin{lemma}[Realization of splits]\label{lem:realize}
A compatible system of nonformal splits is displayed by a tree carrying
the rows, with one edge per distinct split.
\end{lemma}

\begin{proof}
For the empty system use a single vertex. Otherwise choose $a\in U$
and name each split by the side avoiding $a$. For two names, the
intersection of their complements contains $a$. Compatibility therefore
says precisely that the names are disjoint or nested. We call a family
with this property \emph{laminar}.

Make a vertex for each distinct name and add a top vertex. Join each
name to its least strict superset among the names, or to the top if
there is none. The strict supersets form a chain since the name is
nonempty. Thus parents are unique, and every upward path ends at the
top. Place each row at the least name containing it, or at the top if
none contains it. The rows below the incoming edge of each name are
exactly its members.
\end{proof}

\begin{lemma}[Split criterion]\label{lem:criterion}
An unrooted witness exists exactly when $\Psi(\cols,\varnothing)$
holds. In this case at most $2m$ edges suffice.
\end{lemma}

\begin{proof}
The edge splits of a witness are compatible. Cutting two distinct edges
leaves two end regions facing away from one another, whose row sets are
disjoint. In a nonconstant column the vertices labeled one form a
nonempty connected subtree. Each component of its complement attaches
by exactly one edge, since the tree is connected and acyclic. Its rows
therefore form a side, possibly empty. There are at most two such
components, giving~\eqref{eq:parts}. For $S_i=U$ use
$(\varnothing,\varnothing)$ and for $S_i=\varnothing$ use
$(U,\varnothing)$ regardless of any unobserved labels.

Conversely, retain the distinct nonformal splits used
in~\eqref{eq:parts} for nonconstant columns and apply
Lemma~\ref{lem:realize}. Label constant columns uniformly. In each
other column delete the edges for the nonempty parts. For one part
we can label its side zero and the other side one. For two parts the
edges are distinct, since the parts are disjoint, nonempty and do not
cover $U$. The cuts give two end regions and a middle region.
If exactly one selected side contains the middle, it contains the
other selected side, contradicting disjointness of their nonempty row
sets. If both contain the middle, their union covers the tree,
contradicting $S_i\ne\varnothing$. Hence the selected sides are exactly
the end regions. Label them zero and the connected middle one.

The assignments for all columns coexist on the same tree. Each column
uses at most two edges, giving the bound. To display additional
prescribed splits one may apply the same labeling argument before
discarding any unused edges.
\end{proof}

Without external prescriptions, one vertex suffices if either
dimension is zero. For $n=1$
all columns are constant. Distinct leaves can always be obtained by
attaching labeled copies at the placements. The edge bound uses
the original convention.

\subsection{Forced parts and the location of a split}\label{sec:extension}

A split $[D]$ \emph{four-crosses} column $i$ if each side contains
a zero and a one. Equivalently, $[D]$ and $[Z_i]$ are incompatible.
The latter split need not be present in a witness.

\begin{lemma}[Forcing]\label{lem:force}
If $[D]$ four-crosses $i$, then every realization of~\eqref{eq:parts}
compatible with $[D]$ has, up to exchange,
\begin{equation}\label{eq:force}
             X_i=D\cap Z_i,\qquad Y_i=Z_i\setminus D .
\end{equation}
\end{lemma}

\begin{proof}
A part meeting both sides of $[D]$ would have to contain one side
in full by compatibility. Both sides contain a one. Thus each part
lies on one side, and each side needs a part because it contains a zero.
\end{proof}

\paragraph{Closure.}
Start $\close(\cols,\req)$ by inserting the prescriptions. At every
insertion ignore duplicates, reject incompatibility with any current
split and queue each genuinely new split. Test every queued split
against all columns. At a four-crossing insert the splits of both
parts in~\eqref{eq:force}. Return the system when the queue empties.
Induction using Lemma~\ref{lem:force} shows that every insertion is
necessary in any extension.

For $n\geq2$ fix $a\in U$ and put $V=U\setminus\{a\}$. Orient names
away from $a$. We may always add $V$ and its singletons, the names of
the pendant splits. They are compatible with every split and never
four-cross a column. The nonempty names form an inclusion tree rooted
at $V$. Its leaves are the $n-1$ singletons, and the children of each
internal node partition that node because all singletons are present.
Each internal node has at least two children. With $I$ internal nodes
there are $I+n-2\geq 2I$ edges, so the tree has at most $2n-3$ nodes.
This bounds every compatible list of distinct nonformal splits and
proves termination of closure. We call such a tree a
\emph{hierarchy}. Repeatedly grouping two children at a node with
at least three children refines it to a binary hierarchy without
losing any name. Attaching the leaf $a$ above $V$ then gives an
unrooted binary leaf tree displaying the original splits.

\begin{lemma}[Location of a missing split]\label{lem:location}
Suppose a compatible system $\hier$ contains all pendant splits.
A nonformal split compatible with $\hier$ but absent from it groups
children at a unique node. Specifically, if $C$ is its name, then at
the least node $H$ containing $C$ it is a union of at least two and
fewer than all children of $H$.
\end{lemma}

\begin{proof}
The containers of $C$ form a chain including $V$, and $C\subsetneq H$.
Any child meeting $C$ is contained in $C$ by laminarity and the
minimality of $H$. The children partition $H$, and $C$ is neither a
child nor $H$. At a strict ancestor it lies in just one child, proving
uniqueness.
\end{proof}

At a node $H$ with children $H_1,\ldots,H_k$, the \emph{branch blocks}
are $H_1,\ldots,H_k,U\setminus H$. Even at $V$ there is an outside
block, namely $\{a\}$. If the name of the missing split is $S_i$,
then the zeros include this entire outside block. Omitting it would
lose precisely the information needed to recover the two zero parts.

We call an edge incidence at $H$ a \emph{port}. Its block consists
of the rows reached through it. In this language a missing split
partitions the ports at one vertex, with at least two ports on each side.
A split inserted at another vertex cannot four-cross it. At an ancestor
the entire lower vertex lies in one branch, and at disjoint vertices
each new name lies outside the other.

\paragraph{Inserting one external split.}
Before propagation, one dense vector costs $O(n)$ time to test and
insert. Discard formal splits and orient the rest. Count leaves and
hits in the proposed name in one postorder traversal. Descend while
one child contains all hits. Equality of the stopping node's size
with the hit total detects a duplicate. Otherwise a partially hit
child certifies a crossing, since some hit is outside it. If there is
none, group exactly the fully hit children. The traversal, descent
and relinking together visit $O(n)$ incidences.

\subsection{Extension by independent local solutions}

\begin{theorem}[Unrooted extension]\label{thm:extension}
For every list of columns and every system of prescribed splits,
\begin{equation}\label{eq:extension}
 \Psi(\cols,\req)\quad\Longleftrightarrow\quad
 \Psi(\cols,\varnothing)\ \text{and}\ \close(\cols,\req)
 \text{ succeeds}.
\end{equation}
More precisely, in a successful closure with all pendant splits,
settle any columns already represented by two sides. Feasibility
subject to the closure is equivalent to independent feasibility of
the remaining columns at each location, with the ports as rows.
\end{theorem}

\begin{proof}
For necessity in~\eqref{eq:extension} forget the prescriptions and use Lemma~\ref{lem:force}.
For sufficiency the assertion is immediate with at most one row.
Fix an unconstrained witness to~\eqref{eq:parts} and let $\hier$ be
the successful closure with the formal and pendant splits included.

If a column four-crosses a member of $\hier$, use~\eqref{eq:force}
for any one such member. Both resulting splits belong to $\hier$.
They are compatible with every other crossing member, so
Lemma~\ref{lem:force} gives the same unordered pair for each.
For any remaining column with $[Z_i]\in\hier$ use $(Z_i,\varnothing)$.
Keep also any other available representations by displayed sides.

Every split $[Z_i]$ still to be treated is compatible with $\hier$ and
absent from it. Assign its column to the node $H$ of
Lemma~\ref{lem:location}, using the name $Z_i$ or $S_i$ according to
which avoids $a$. Both $Z_i$ and $S_i$ are unions of branch blocks at
$H$. We now construct all parts assigned to a given node simultaneously.

Choose one row in each branch block at $H$, let $R_H$ be the set of
these representatives and let $\rho_H:U\to R_H$ send each row to its
representative. Restrict the fixed witness to $R_H$ by intersecting
every side with $R_H$. Empty intersections of sides remain empty, so
compatibility persists, as do the disjoint unions in~\eqref{eq:parts}.
This gives a necessary local solution even from a witness ignoring the
prescriptions. Conversely, given any such local solutions, replace each
local side $E$ at $H$ by
$\rho_H^{-1}(E)$. Inverse images preserve complements, intersections
and disjoint unions. In particular the new parts for $i$ have union
$\rho_H^{-1}(Z_i\cap R_H)=Z_i$, since each block is monochromatic
in $i$. The use of one map for this entire group preserves mutual
compatibility.

Orient the expanded splits away from $a$. Each nonempty name is a
union of children of $H$, because the outside block containing $a$
is indivisible. It is therefore compatible with the old hierarchy.
At disjoint nodes the new names are disjoint. At a strict descendant
they lie within a single child of the ancestor, and any new name at
the ancestor contains that child or misses it entirely. Combining the
expansions with $\hier$ now gives the required system.
\end{proof}

For example, a settled column can be crossed again. With six rows,
write $14$ for $\{1,4\}$ and similarly for other small sets. The
split $[14]$ forces the parts $1,23$ of $123$. After inserting $[23]$
we can group $14$ with $5$. The new split $[145]$ crosses $123$
again, with the same consequences.

\paragraph{Two rounds of propagation.}
On six rows take zero sets $246,235,1345$ and prescribe $[2346]$.
Only $235$ initially four-crosses the prescription. It forces $[23]$
and $[5]$, both compatible with $[2346]$. In the second round $[23]$
forces $[2],[46]$ from $246$ and $[3],[145]$ from $1345$. The splits
$[46]$ and $[145]$ are incompatible. With no prescription we can use
\[
          (246,\varnothing),\qquad (2,35),\qquad (4,135).
\]
Indeed $135$ is complementary to $246$, and $35\subseteq135$.

For a successful cascade take zero sets $2456,256,2345$ and prescribe
$[56]$. The last column forces $[5],[234]$. Then $[234]$ forces
$[24],[56]$ from the first column and $[2],[56]$ from the second.
The parts $(24,56),(2,56),(234,5)$ meet all requirements.

\section{Linear-time unrooted recognition}\label{sec:linear}

A high-degree vertex presents two difficulties. There are many ways
to group its branches, and the cost of following a bad choice to a
conflict can far exceed the cost of a good choice. We first reduce
the list of choices to three. We then show how to retain the work
that produced the list and how to limit the time spent on failures.

\subsection{Intersections of crossing zero sets}\label{sec:intersect}

Work on the ports of one vertex. A \emph{loose} column needs a
representation~\eqref{eq:parts}. A \emph{mandatory} cut must be
displayed as a single split. A loose column is \emph{live} if it
has at least three zero ports and at least two one ports. All smaller
patterns are settled by the port edges themselves, using at most two
zero ports or the unique one port. Constants need no edge. Write
$A\pitchfork B$ when $[A],[B]$ are incompatible.

\begin{lemma}[Crossing intersections]\label{lem:inter}
Suppose $A\pitchfork B$ and both sets are disjoint unions of at most
two sides on the same tree. Then $E=A\cap B$ has the same property
on that tree. Moreover,
\begin{enumerate}
\item For $E=\{x\}$ the tree displays $[A\setminus\{x\}]$ or $[B\setminus\{x\}]$.
\item For $E=\{x,y\}$ it displays at least one of $[E]$, $[A\setminus\{x\}]$, $[A\setminus\{y\}]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $A=X\dot\cup Y$ using its two sides. If a part is mixed for $B$, its
complement contains the two colors outside $A$, so Lemma~\ref{lem:force} forces its
intersection with $B$ and the remaining zeros of $B$. Both $X$ and $Y$ cannot be
mixed. Otherwise both would force the same partition of $B$, with one part inside
$X$, one inside $Y$, leaving no part for $B\setminus A$. If neither is mixed, the
nonempty proper intersection $E$ is exactly one of the parts and the other equals
$A\setminus E$. If just $X$ is mixed, $X\cap B$ is a side and $Y\cap B$ is either
empty or $Y$. This proves the first assertion. When $|E|=1$, the mixed case forces
$B\setminus E$ as its other side. When $|E|=2$ and $E$ is not a side, $Y$
contributes exactly one element of $E$, and $X=A\setminus Y$ is one of the listed
sides.
\end{proof}

For a three-element zero set, at least one of its three pairs is a side in a binary
refinement. For two nonempty parts one is a pair. A whole three-leaf side contains a
cherry by taking the deepest branching inside that side. Pair splits of live triples
are nonpendant. All candidates in Lemma~\ref{lem:inter} are also nonpendant when
$A,B$ are live.

For example on eight ports take $A=\{1,2,3,4,5\}$ and $B=\{3,4,5,6,7\}$. The eighth
port witnesses a one outside both. Regardless of how the original sets use their two
pieces, a binary solution must display one of $[34],[35],[45]$, by applying the
triple rule to $A\cap B$. Neither original zero set has to be presumed to be a side.

Thus one may descend through intersections with live columns until
a triple is reached, a crossing gives a one- or two-element
intersection, or there is no crossing. In the last case we can
impose the current set as a side by Theorem~\ref{thm:extension}.
Every intersection in this descent may itself be imposed as a loose
column. Rebuilding the descent after every change of degree would be
too expensive.

\subsection{Retaining a chain through several refinements}

Start an \emph{epoch} at one vertex with $d$ ports and $p>0$ live original columns.
Original columns are the unsettled input columns here. Choose $A_0$ of \emph{minimum
zero count} $a$, and set $\sigma=d-a$. Keep the original columns unchanged and build
a chain
\[
 A_0\supsetneq A_1\supsetneq\cdots\supsetneq A_k,\qquad
 A_{i+1}=A_i\cap B_i.
\]
Here $B_i$ is an original zero set crossing $A_i$ and a descent is made only if the
intersection has at least three ports. Stop at size three, no crossing, or crossing
with intersection of size one or two, recording the last pivot in the latter case.
Only original columns need to be searched since earlier chain members are nested.
Add $A_1,\ldots,A_k$ as temporary loose columns. Let
\[
 a_i=|A_i|,\quad b_i=a_i-a_{i+1},\quad
 L=\max_{0\le i\le k}\min(a_i-2,d-a_i-1).
\]
We have $1\le L\le(d-3)/2$. Each $b_i\le\sigma$ since every original column has at
most $\sigma$ ones.

Assign mass $d-2$ to a vertex of degree $d$. Grouping $t$ ports on one side of a new
edge gives degrees $t+1$ and $d-t+1$, conserving mass.
After a successful closure at this vertex, each new vertex corresponds to a
partition of the original $d$ ports into its branch blocks. Its degree $d'$ is the
number of blocks. Continue the same epoch at any vertex with $d-d'<L$. There is at
most one such vertex. Indeed its mass $d'-2$ would exceed half of $d-2$, and
splitting preserves the sum of the masses. At every other vertex discard all
remaining temporary columns after closure and start independently with the live
originals there. When testing the threshold again, \emph{keep the original $d$ and
$L$}.

\begin{lemma}[Retained chain]\label{lem:chain}
At any continuation vertex at least one chain member is live. Take the deepest such
member. If it has size three, use its three pair choices. If it has size at least
four, either it has the recorded no-crossing stop, or its recorded pivot is still
live, still crosses it, and now intersects it in one or two ports.
\end{lemma}

\begin{proof}
Choose one representative per new branch block from the original $d$ ports. Restrict
all original and temporary columns to these same representatives. Each color count
can fall by at most $\delta=d-d'$. A settled column projects to a star pattern. In
fact a displayed side seen at the new vertex is contained in one branch block or
includes all but one branch block, so its projection is empty, full, a singleton or
a co-singleton. The disjoint union of two such sides is still a star pattern. A
column at another location is constant outside at most one branch block and also
projects to a star pattern. These arguments apply after multiple closures since a
settlement uses displayed sides that persist, and a column left in another region
stays there or becomes settled. If a temporary column has been dropped in a
different region, the same outside-block argument applies. A live column here has
monochromatic blocks and agrees with its projection for every representative choice.
Thus a nonstar projection must still be live here.

A member attaining $L$ keeps at least three zeros and two ones since $\delta<L$. Let
$A_i$ be the deepest live member, and use primes for projections. If $|A_i'|\ge4$,
its original stopping rule was not the triple rule. With no crossing originally,
compatibility persists under restriction and the other chain members are nested with
it. Otherwise let $B_i$ be the saved pivot. For $i<k$, $A_{i+1}'=A_i'\cap B_i'$ is a
star pattern by maximality of $i$. It has at least two ones since it is contained in
$A_i'$, so it has at most two zeros. For $i=k$ this bound follows from the original
small intersection. Now $|B_i'|\ge a-\delta\ge3$ by minimality of $a$ and $L\le
a-2$. If the pivot were absent, its projection would have at most one port labeled
one, implying $|A_i'|\le2+1$, a contradiction. Both patterns are therefore live at
this vertex. Each of the four original nonempty quadrants is a union of whole
blocks, so all four remain nonempty, proving the assertion.
\end{proof}

The conclusion uses a full closure before a continuation. In an unfinished trial a
crossing can be waiting for its two mandatory cuts. No projection test is made at
that time.

\begin{lemma}[Preparing an epoch]\label{lem:epoch}
Preparing the chain takes $O((d+p)L)$ time and $O(d+p)$ auxiliary
words besides the storage for column bits.
\end{lemma}

\begin{proof}
Store one column index, zero count and intersection count $h_j=|A_i\cap Z_j|$ per
original. Initialize the array of $h_j$ by scanning all ports once and reading the
$p$ bits only for ports of the smaller color of $A_0$. If these are ones subtract
the tallies from the column totals. At stage $i$, test the four counts
\[
 h_j,\quad a_i-h_j,\quad |Z_j|-h_j,\quad d-a_i-|Z_j|+h_j.
\]
A positive test on all four gives a crossing. Scan the $p$ totals for a pivot,
breaking ties deterministically. When descending, write the new column on all $d$
ports by taking the maximum of the two observed bits. On each of the $b_i$ removed
zero ports decrement the corresponding $h_j$ in a scan of the $p$ originals. This
also proves the count invariant for the next iteration. No array is indexed by an
unbounded set value. Record a pivot index for each link. The cost is bounded by a
constant times
\[
 (k+1)(d+p)+p\left(\min(a,\sigma)+\sum_{i<k} b_i\right).
\]
The minimum is at most $L+2$. If $a\le L+2$, the sum of the decreases is at most
$a$. Otherwise $\sigma\le L+1$. While $a_i>L+2$ the definition of $L$ implies
$d-a_i\le L+1$. If the chain never reaches $L+2$ or below, the decrease is at most
$L+1$. At a first transition to $a_{i+1}\le L+2$, the old size is at most
$L+2+\sigma$ and $d\le L+2+\sigma+L+1\le3L+4$. Thus in all cases
\[
 k\le\sum b_i\le7L,\qquad \min(a,\sigma)+\sum b_i\le10L.
\]
This handles columns that are almost entirely zero. Only the current ports need
entries in the reserved storage for temporary bits.
\end{proof}

\subsection{Local closure as tree surgery}\label{sec:surgery}

Start with a star for $n\ge3$. At a vertex keep its port array, a
list of tasks, their number and a pointer to a mandatory task if one
exists. A task records its column index, zero count and whether it
is mandatory. Give each original port its row number and allocate two
consecutive ports for the two ends of each new edge. Moving a port
preserves the edge identifier and needs no change at its far end.
Since at most $n-3$ internal edges are possible, $3n$ bit positions
per column suffice. In the array $M[i,x]$ of bits a mandatory task
uses zero to designate the side required at that location.

On installing a task, settle constant and loose star patterns as
above. A mandatory cut with a singleton side uses that port edge.
A mandatory pair with at least two opposite ports must still be
inserted. For an input character record the edge used or defer a
pendant lookup by recording the immutable port array and the color
to find. Prescriptions and temporary columns never cause label flips.

\paragraph{One step of closure.}
Insert the proposed split once, if present, then repeatedly take
a vertex with a mandatory cut and insert it. Split its ports into
$D,E$, where $2\le t=|D|\le|E|$. The new vertices have port sets
$D\cup\{x\}$ and $E\cup\{y\}$, with $x,y$ opposite ends of the new
edge. For each task count its zeros in $D$ and subtract from its
total for $E$. Call a side mixed if both bits occur in it.
\begin{enumerate}
\item If both sides are mixed, a mandatory task rejects. For a
loose task set both new bits to one and install a mandatory task
on each side with its own zero count. These are precisely the two
parts forced by Lemma~\ref{lem:force}.
\item If only $D$ is mixed, set the bit at $x$ to the common bit on
$E$ and install the same kind of task on $D\cup\{x\}$, updating its
count. Use the symmetric rule if only $E$ is mixed. The opposite
branch is monochromatic and collapses to one port.
\item If neither is mixed, the nonconstant task is the inserted
cut. Settle it on the new edge. This includes the mandatory task
that specified the cut.
\end{enumerate}
Visit the new vertices on a stack. A loose task follows a unique
path until settlement or its first crossing. Its two mandatory
descendants can never meet again, so each index occurs at most once
at a vertex. Old bits never change. Once settled, a representation
satisfies every later forcing test. Thus exhausting the stack gives
full closure, and a conflict rules out the proposed cut in any
extension. Every step increases the number of internal vertices.

A choice is specified by two ports or by a column with at most one
port excluded. Two scans of the port array suffice to mark the
sides and build the two new arrays. With $p$ tasks the step costs
$O(W)$, including on failure, where
\[
                      W=1+d+p+tp .
\]
Only the $t$ smaller-side bits of each task are scanned. Deferred
lookups avoid a full scan per crossing.

\paragraph{Geometric budgets.}
From the same vertex try each listed cut with budget $1+d+p$.
Adopt the first complete success. Reject if every trial reports
conflict. Otherwise double the budget and repeat in fixed order.
Reserve $1+d+p$ before computing flags at each step and $tp$ before
building the new vertices. An unavailable reserve interrupts the
trial without declaring a conflict. Stack visits cost constant time
per entry, with at most two new entries per split.
Use a private suffix of port numbers, arrays and records, rewinding
the allocation pointers on failure. Each reused bit is written before
it is read. No copy of the whole tree is needed.

If the winning trial has total weight $W_*$, its final budget is at
most $2W_*$. Otherwise the same deterministic trial would already
have finished in the preceding phase. For a final rejection take
the largest full failing weight instead. At most three trials per
level and the geometric sum give a bound of $12W_*$ on total
allocated budgets, including all discarded work.

\subsection{Construction and total cost}

\paragraph{Initialization.}
Install the input columns and all distinct nonpendant prescriptions
on the star. Stream the vectors through a binary trie, orienting
each to miss the same row. Ignore formal and pendant splits and
reject upon finding more than $n-3$ distinct nonpendant ones.
This takes $O(n)$ per vector and $O(1+n\min(n,q))$ words. Perform
closure with no optional cut, rejecting any conflict.

Before starting epochs, compress equal profiles \emph{once per vertex of the initial
closure}. If it has $D$ ports and $P>0$ live columns, sort the ports by those $P$
bits using one stable two-bucket pass per column. Compare adjacent profiles to
delimit runs. This takes $O(DP)$ operations including all copies and temporary
arrays. Let $r$ be the number of runs. A solution on representatives is necessary by
restriction and sufficient by replacing every run representative with its whole run.
Settled columns and columns in other regions use the old tree as in
Theorem~\ref{thm:extension}. If $r>2P+1$, reject. Indeed a solution on these $P$
coordinates would have at most $2P$ edges after contraction by
Lemma~\ref{lem:criterion} and cannot carry more distinct profiles than vertices.

For $r\ge3$ put a new stem on every nonsingleton run. Its outer endpoint has all the
ports of the run and the return incidence of the stem. At the center the stem
represents the common profile, copied once in $P$ coordinates. Leave singleton ports
in place. Recount the zeros at the center and settle any new stars. For $r=2$ all
live columns use the same split. Use an existing singleton port if available,
otherwise one new edge joining the two runs. There is no center of degree two. The
case $r=1$ is impossible with a live column. With $P=0$ finalize the vertex
immediately.

\paragraph{Refinement.}
Process the compressed centers one at a time. At each vertex with
live originals start an epoch. Find the deepest live chain member
by scanning the task list. Use its three pair choices at size three,
its own cut at a no-crossing stop, and otherwise the choices of
Lemma~\ref{lem:inter} from a scan with its saved pivot.
Run the budgeted trials. At each returned vertex of degree at most
$d-L$ discard temporary tasks and schedule the vertex for a fresh
epoch if it still has originals. Continue the same epoch at the
unique larger vertex if there is one. The initial degree $d$ and
threshold $L$ stay fixed until this epoch ends. Store the chain
position with the task and break ties by input and list order.

\begin{proof}[Correctness of the dense algorithm]
At each stable vertex, the original live tasks are precisely its unresolved local
obligations. Every settlement uses existing edges, and any live temporary tasks
impose additional necessary conditions of the current augmented problem. At creation
their necessity follows from Lemma~\ref{lem:inter}. If the active problem is
feasible, a binary refinement of a solution supplies a listed pair for a triple.
Lemma~\ref{lem:inter} supplies a listed choice for a small crossing. For a
no-crossing stop the proposed cut is compatible with all remaining zero splits and
hence closes successfully. Lemma~\ref{lem:chain} justifies these alternatives also
on every continuation. At least one choice therefore succeeds on feasible data. By
Theorem~\ref{thm:extension} \emph{any} success permits a solution with that choice.
This statement applies to the current local problem including its temporary columns,
even if another choice would have been more economical. The updates in
Section~\ref{sec:surgery} preserve all remaining obligations. Temporary columns can
be forgotten at the end of an epoch. They were used to find a refinement, and
deleting constraints cannot destroy feasibility. All mandatory cuts have already
been displayed by this point. Thus none of the rejection rules discards a feasible
input.

Conversely, acceptance leaves no original task outstanding. The rules recorded
either uniform colors, one split, or two splits with disjoint zero parts for every
input column. Indeed a loose task follows a unique branch until settlement or its
first forcing. Its two mandatory descendants then represent the two actual disjoint
zero parts under expansion, and subsequent contractions of homogeneous blocks within
either task preserve its cut exactly. The same preservation applies to each
prescription. Every record uses a final tree edge, so~\eqref{eq:parts} holds
simultaneously. This proves soundness without any initial feasibility assumption.
Each step in a descent shortens the zero set and each successful refinement adds at
least one internal edge. The split bound in Section~\ref{sec:extension} and
finiteness of the work lists give termination.
\end{proof}

\paragraph{Output.}
Make one vertex for each final internal port array and one leaf for each row. A
linear scan fills the two endpoints of every edge by port number. Read each
settlement once. An explicit edge takes constant time. A deferred star lookup scans
its immutable port array for the selected color in that coordinate. There are at
most two records per real coordinate, each costing at most $O(n)$, hence
$O(nm+n+m+1)$ including setup. This lookup is part of solving the matrix. Once the
flip lists are built, forming the compact output takes $O(n+m+1)$ further time.
Traverse from the leaf of the first row with its input vector. Across an empty list
inherit the current compact vertex, otherwise create a vertex with that parent and
list. At each row leaf write its compact placement. An edge with multiple events is
retained once. By Lemma~\ref{lem:criterion} each change reverses just the specified
coordinate, independently of which side holds the first row. Copy the parent vector
and perform the flips to obtain explicit labels in $O((m+1)(e+1))$ operations. The
uncontracted port tree with the same flip lists certifies $\req$. Requiring
simultaneous display after contraction with the $2m$ bound would be impossible, for
example with $m=0$ and a nonformal prescription.

\paragraph{Boundary cases.}
For zero rows choose a single vertex with any vector, for instance all zeros. For
one row use its vector. For two rows use the edge joining them with precisely the
differing coordinates, contracting it if empty. All prescriptions on these grounds
are formal or already represented before contraction. For three rows every column is
a star pattern and every split is formal or pendant. With no columns only the
prescriptions require processing and the contracted tree is one vertex. A single
column always works without requirements, and with them the same forcing rules
apply. Equal rows may still occupy distinct original leaves for display. Equal
columns are indexed separately and their bits are output separately. Constant
columns never flip, including both empty-support and full-support columns.

\paragraph{Amortization.}
Put $H=(n+1)(m+q+1)$ and $q'=\min(n,q)$. We bound first the
initial closure and all committed splits. A final failure requires
a separate charge.

\paragraph{One task path.}
Splitting degree $d$ on a smaller side of size $t$ makes degrees $t+1$ and $d-t+1$.
Either child has lost at least $t-1\ge t/2$ in degree. Thus on a path starting at
degree $D$ the sum of $t$ is at most $2D$. If the last scan ends in settlement or
failure, allow a notional child for that split. One original column follows a single
path and forks at most once, into two mandatory paths. Counting the common prefix
twice is safe. Over committed closures and the initial call, all original and
prescribed tasks together pay at most $4n(m+q)$ for the $tp$ terms. Compression does
not increase degree along a continuing path. Initially there are at most $2m+q'$
split attempts including a possible terminal conflict. Each selects a mandatory task
that is never selected again, and at most two such tasks are made per loose column.
In particular even the $d$ overhead in this uncompressed phase costs only $O(H)$.

\paragraph{Local sizes.}
Index the nontrivial compressed centers by $j$, their sizes by $r_j$, and their
precompression live counts by $P_j$. An original column has only one live location,
so $\sum P_j\le m$. Since $r_j\le n$ and $r_j\le2P_j+1\le3P_j$,
\[
 \sum_j r_j^2\le3nm.
\]
The initial closed tree has total internal degree at most $3n$ for $n\ge3$. The
one-time compression scans cost $O(nm+n)$. Within a center of size $r$, at most
$r-3$ internal edges can be added since each split divides mass $d-2$ into two
positive masses. Summing degree overhead for all committed local splits gives at
most $\sum r_j^2$.

\paragraph{Epoch charges.}
Regard the $r-2$ initial mass units of a compressed center as tokens. Give a
vertex of degree $\ell$ exactly $\ell-2$ tokens. Splitting off $t$ neighbors
preserves this assignment, since $(t+1-2)+(\ell-t+1-2)=\ell-2$. A token follows
one path. When it leaves an epoch of initial degree $d$ for a new epoch its path has
lost at least $L$ in degree by the continuation rule. If its path terminates before
that much loss, charge the last $L\le d$ to the remaining degree at the start of
this last epoch. In the event of global rejection any still-active path is simply
terminated. Consequently the sum of $L$ along one token path is at most $r$. Since
$d\ge5$ at epoch starts, $d\le(5/3)(d-2)$. The same loss argument applies separately
to each original column along the path on which it remains loose, ending at its
first crossing or settlement. We get
\[
 \sum_{\rm epochs}dL\le(5/3)\sum_j r_j^2\le5H,\qquad
 \sum_{\rm epochs}pL\le nm.
\]
This pays Lemma~\ref{lem:epoch}, including the copies of the derived columns. The
column argument stops when the column forks. Only the path up to that moment was
charged for preparation.

\paragraph{Temporary tasks.}
A round of trials starts at a vertex of degree $\ell$ with at most $\ell$ live
temporary columns. In fact the surviving chain is strictly nested. Two distinct live
members differ on at least one whole current block, since the original sets differed
and the blocks are homogeneous for both. For the committed closure let $\ell_*$ be
its largest final degree and $\Delta=\ell-\ell_*$. On any path of this closure the
sum of smaller-side sizes is at most $4\Delta$. To see this, follow the path to a
largest final vertex until the paths diverge, counting the separating split on the
largest path. This prefix costs at most $2\Delta$. All mass off the largest final
vertex totals $\Delta$, so the divergent child has degree at most $\Delta+2$, with
at most $2\Delta$ still to pay since the final degree is at least three. If a task
ends early, extend the path arbitrarily for the bound. One temporary task forks at
most once, hence accounts for at most $8\Delta$ units. Every token passing through
the round has lost at least $\Delta$ on departure. Charging tokens again gives
\[
 \sum_{\rm committed\ rounds} \ell \Delta\le(5/3)\sum_j r_j^2\le5H.
\]
All committed $tp$ terms due to temporary columns therefore sum to at most $40H$.
This argument allows many identical mandatory descendants at small degrees.

\paragraph{Failures and space.}
These estimates bound the sum of $W$ by $O(H)$ since $t\ge2$.
One last rejecting round at degree $\ell$ has at most $\ell$ split
attempts per complete trial, each of degree at most $\ell$.
At most $m+\ell$ source tasks each pay at most $4\ell$ in smaller-side
charges. Thus its largest weight is $O(\ell^2+\ell m)=O(H)$ by the
compressed size bound. The geometric budgets now give $O(H)$ even
on rejection. Finding choices costs one task and port scan per
round. Filtering and dispatching returned lists visits at most two
new tasks per scanned task. Initialization and output also fit $O(H)$.

The matrix of port bits needs $3n$ positions for each of $m+q'$
indices and at most $\min(n,2m+1)+1$ temporary indices, reused
between epochs. After streaming, the entire weight argument uses
$q'$ in place of $q$. Even retaining all committed arrays for
deferred lookups, and one private trial by the single-trial bound,
therefore fits $O((n+1)(m+1+q'))$ working words. Resident
prescriptions, if required, incur their own input storage.

\subsection{Zero triples and the dense lower bound}

\begin{proposition}[Zero triples]\label{prop:triples}
Suppose $n\geq4$ and $|Z_i|=3$ for every $i$. Unrooted feasibility is
equivalent to the existence of a matching on $U$ such that each $Z_i$
contains an entire matched pair.
\end{proposition}

\begin{proof}
By Section~\ref{sec:extension}, take a binary leaf tree
displaying all required splits. If a triple is a single side, its three-leaf
branch, rooted at the endpoint of the cut, has two sibling leaves.
Their pair is itself a side. If the triple has two nonempty parts,
one part already has size two. Two distinct overlapping pairs give
incompatible splits, since their union has size three and there is a
row outside it. All distinct pair sides therefore form the desired
matching.

Conversely the splits of disjoint pairs are compatible, and the third
row of each triple supplies a pendant side. Equation~\eqref{eq:parts}
and Lemma~\ref{lem:criterion} apply.
\end{proof}

For $n=3$ one pair suffices. For $n<3$ there are no triples.
This matching condition is the existence of a pairing strategy for
Breaker on a 3-uniform hypergraph, known to be polynomially
decidable~\cite{csernenszky,hegyhati}. Give each pair weight equal
to the number of zero triples containing it, counting multiplicities.
Since a triple contains at most one edge of a matching, feasibility
is equivalent to maximum matching weight $m$. With prescribed splits
one must also test closure by~\eqref{eq:extension}.

\begin{proposition}[Sensitive cells]\label{prop:dense}
For $n,m\ge7$ unrooted decision requires at least $(n-4)(m-6)$
cell probes in the worst case, or at least
$\lceil(n-4)(m-6)/w\rceil$ word probes for packed bits.
\end{proposition}

\begin{proof}
Use rows numbered from zero. Take three triples $\{0,2,j\}$ and three $\{1,3,j\}$
for $j=4,5,6$. Put zero set $\{0,1\}$ in every other column. The first six columns
are feasible and force the pairs $02,13$ in any covering matching, since avoiding
one of these pairs would require matching its two rows to three distinct third rows.
The other columns are automatic star patterns. In any of the last $m-6$ columns
change a single one to zero at any row $x\ge4$. This adds the triple $\{0,1,x\}$,
which neither forced pair nor any disjoint matching extension can hit. The triple
equivalence applies to this subfamily, so the changed instance is infeasible. The
deterministic computation on the unchanged instance must read every word containing
any such cell, since an unread change would leave all answers to probes unchanged.
\end{proof}

This proves the dense bounds of Theorem~\ref{thm:unrooted}.
Appendix~\ref{app:sparse} gives the linear algorithm for triples
supplied by indices and a sharp bound on the number of possible partners.

\section{Linear time for one-sided pins}\label{sec:directed}

For a directed tree, call the rows below an edge its \emph{clade}.
Put $T_i=S_i\cup P_i$. A binary zero in column $i$ is post-loss exactly when its path contains
both events of $i$. This yields a set description that retains the
distinction between the two types of zeros.

\begin{lemma}[Directed certificate]\label{lem:certificate}
A directed witness exists if and only if all the sets $A_i,B_i$ can
be chosen in a single laminar family with
\begin{equation}\label{eq:certificate}
       P_i\subseteq B_i\subseteq U\setminus(S_i\cup F_i),
       \qquad A_i=S_i\cup B_i .
\end{equation}
Such a family gives a tree with at most $2m$ single-event edges.
In particular the directed problem belongs to $\NP$.
\end{lemma}

\begin{proof}
Take $A_i$ and $B_i$ to be the clades of the gain and loss of $i$,
respectively, using the empty set for an absent event. Clades are
laminar, and states $0,1,2$ occur on $U\setminus A_i$, $A_i\setminus B_i$
and $B_i$, respectively.

Conversely build the inclusion tree of the distinct nonempty sets,
placing a new all-zero root above all maximal sets. Here we use the
sets themselves, without taking complements. Replace the incoming
edge of each set by a chain of its events, gains before losses.
Place a row at the bottom of the chain of its least container, or
at the root if it has none. Its path contains exactly the events
whose sets contain it. For $B_i\subsetneq A_i$ a nonempty loss is
below the gain. When $A_i=B_i\ne\varnothing$ both events occur in
order on one chain. Empty event sets need no edge. Thus every cell
has an allowed state. The root, parent indices with signed column
labels for events, and row placements encode the tree. There are at
most two edges per column, and either this encoding or the family
in~\eqref{eq:certificate} can be checked in polynomial time.
\end{proof}

\paragraph{Clade forcing.}
We may prescribe a family $\req$ of clades to be laminar
together with the sets in~\eqref{eq:certificate}. They need not
carry events. We treat the empty clade as formal.
Two sets $D,S$ \emph{cross} if $D\cap S$, $D\setminus S$ and
$S\setminus D$ are all nonempty. The complement of their union
can be empty.

If $D$ crosses $S_i$, it forces
\begin{equation}\label{eq:cladeforce}
              A_i=D\cup S_i,\qquad B_i=D\setminus S_i .
\end{equation}
Indeed, $A_i$ meets $D$ and reaches outside it, so contains $D$.
Thus $B_i$ contains $D\setminus S_i$ and misses $D\cap S_i$.
It must be contained in $D$ by laminarity, proving both equalities.

There is a second necessary condition. For every clade $D$ in
the joint family,
\begin{equation}\label{eq:pin}
      \varnothing\ne S_i\subsetneq D
      \quad\Longrightarrow\quad A_i\subseteq D
      \quad\Longrightarrow\quad P_i\subseteq D .
\end{equation}
Indeed, $A_i$ meets $D$. If $A_i$ reached outside $D$, it would
contain $D$. Then $B_i=A_i\setminus S_i$ would contain both
$D\setminus S_i$ and a row outside $D$, yet miss $S_i$ inside $D$.
Thus $B_i$ would cross $D$. When $D=S_i$ the loss clade may
lie entirely outside $D$.

\paragraph{Directed closure.}
Assume one pin direction throughout. For empty supports choose
$(A_i,B_i)=(\varnothing,\varnothing)$ if $P_i=\varnothing$ and
$(U,U)$ otherwise. In the latter case $F_i=\varnothing$. These
choices are compatible with all clades. For the remaining columns,
insert the prescriptions, ignoring duplicates and rejecting crossing
clades. Test each new clade $D$ against every such column. If
$S_i\subsetneq D$, require $P_i\subseteq D$. If $D$ crosses $S_i$,
check the forced pair~\eqref{eq:cladeforce} against
\eqref{eq:certificate} and insert both sets. Any failed test or
insertion rejects. Continue until every inserted clade has been
tested. Adjoining $U$ and the singletons is harmless, and the
count in Section~\ref{sec:extension} with $n$ leaves gives at most
$2n-1$ distinct nonempty clades for $n\geq1$.

\begin{lemma}[One-sided extension]\label{lem:one}
Suppose either all $P_i$ are empty or all $F_i$ are empty. A certificate
respecting $\req$ exists if and only if the cell constraints alone are
feasible and directed closure with $\req$ succeeds.
\end{lemma}

\begin{proof}
Necessity follows from~\eqref{eq:cladeforce} and~\eqref{eq:pin}.
For sufficiency fix a witness for the cells alone. Discard the
empty-support columns as above. We may assume $U\ne\varnothing$.
Add $U$ and the singletons to the successful closure to obtain an
inclusion tree. These additions pass both tests. For a forced column
use~\eqref{eq:cladeforce}. Its sets are already in the tree, and any
second forcing clade must give the same pair by laminarity.

\smallskip
\noindent\emph{Locating the other columns.}
Assign each unforced column to the least node $H$ containing
$S_i\cup P_i$. If $S_i=H$, then $P_i=\varnothing$ and
$(A_i,B_i)=(H,\varnothing)$ works. Otherwise $S_i$ is a union of
children of $H$. Indeed, any child meeting $S_i$ cannot cross it, and
a child strictly containing $S_i$ would contain $P_i$ as well
by~\eqref{eq:pin}, contradicting minimality. A child may equal $S_i$
when the post-loss pins lie in other children.

For a fixed $H$ keep only its remaining assigned columns and the rows
in $H$. Intersecting the original certificate with $H$ preserves
laminarity and~\eqref{eq:certificate} for the restricted pins.
Use Lemma~\ref{lem:certificate} to realize this restriction. Within
each child, all rows now have the same \emph{binary profile}, meaning
the list of indicators of state~1 on these columns. We need one row
per child with that profile and with every pin required by any row of
the child. The direction of the pins determines how to obtain it.

\smallskip
\noindent\emph{Only pre-gain pins.}
Place the representative at the lowest common ancestor of the child's
rows. If they all have state~1 in a column, this ancestor is below
the gain and outside the loss. If all have binary zero and some row
is outside the gain, the ancestor is outside it too. Otherwise all the
rows are below the loss and so is their common ancestor. This preserves
the binary profile and every pre-gain pin, since any row pinned to
state~0 places the ancestor outside the gain.

\smallskip
\noindent\emph{Only post-loss pins.}
We merge two rows $x,y$ with identical binary profiles, identifying
their names with their placements during the construction. If the
vertices are comparable by ancestry, keep the deeper one. It retains
every state~2 of the other because this state is irreversible.

Otherwise let $v$ be their lowest common ancestor. It has their
binary profile. For two ones the path between them stays in state~1.
For two binary zeros, state~1 at $v$ would require a loss on each of
two different branches. Detach the child subtree of $v$ containing
$y$ and reattach it at $x$ by the same incoming edge. Since $x$ lies
in the other branch this gives a tree. Keep the event labels and
propagate the states again.

To check the graft, consider a coordinate that changes on the path
from $v$ to $x$. The endpoint profiles agree, so the path must contain
its entire gain-loss pair, changing state~0 at $v$ to state~2 at $x$.
Neither event can occur on the reattached edge or anywhere in the
moved subtree. In this coordinate every vertex of the moved subtree
therefore changes from state~0 to state~2. All other coordinates
inherit the same state at the attachment as before. Thus the incoming
edge retains its transition, all binary profiles persist, and no
post-loss pin anywhere is lost. Row $y$ now also inherits every
state~2 of $x$. Keep $y$ as the merged representative. Repeating the
operation within each child preserves the pins already collected in
all other children.

\smallskip
\noindent\emph{Expansion.}
Restrict the resulting certificate to the representatives and replace
each representative in a set by its whole child. This inverse image
preserves laminarity and set differences. Each required post-loss row
lies in $H$ and its representative has state~2. Every pre-gain pin in
$H$ survives by the ancestor construction, and those outside $H$
are respected because the expanded gain lies inside $H$. Thus the
expanded pairs satisfy~\eqref{eq:certificate} on $U$. They are unions
of children. As in Theorem~\ref{thm:extension}, sets constructed at
disjoint nodes are disjoint, and those from a descendant lie inside
one child of the ancestor. They are also compatible with every clade
of the closure, including the forced pairs. This proves sufficiency.
\end{proof}

\paragraph{Locality.}
The proof gives an exact local problem on the children of $H$.
Keep the assigned columns and put a pin on a child if any of its
rows carries that pin. Local feasibility is necessary by the
representative argument and sufficient by expansion. A new union of
children at $H$ can affect only columns assigned there. At an ancestor
it lies inside one monochromatic child. At a descendant the union
either misses the node or contains it in full, including its post-loss
pins. Disjoint locations are unaffected. Both forced sets at $H$
are themselves unions of the original children.

We may retire a column as soon as the hierarchy contains any legal
pair for it. We can even mark it when the pair is queued, provided
both insertions are compulsory before success. Every clade compatible
with the final pair satisfies~\eqref{eq:cladeforce} and~\eqref{eq:pin}
by their necessity proofs, including clades inserted while the pair
was pending.

\subsection{At most three candidate clades}\label{sec:candidates}

Work on a single local row set $V$ of size $d$. Delete a column from further
consideration once a pair is available in the existing hierarchy. Besides the
empty-support rule, use $(V,\varnothing)$ for a full support, $(S,\varnothing)$ for
a singleton support without post-loss pins, and $(V,V\setminus S)$ for a support
missing one block with no pre-gain pin there. These local decisions realize genuine
event sets in the global hierarchy. For $d\le2$ this suffices. A remaining support
missing only one block forces the clade $S$ by its pre-gain pin. Offer just that
clade. Hence below, $d\ge3$ and every remaining support has size at most $d-2$.

A \emph{proper refinement} means a set of size between 2 and $d-1$. In reasoning
about a feasible instance we may freely add compatible clades, and make a binary
hierarchy by grouping siblings. This keeps every event set. Write $L(X)$ for the
least clade containing a nonempty set $X$ in such a hierarchy, with $V$ included.

\begin{lemma}[Connected unions]\label{lem:union}
A union of nonempty supports connected by intersections can itself be written
$A\setminus B$ with $A,B$ in the witnessing hierarchy, allowing an empty $B$. For
two intersecting differences $R=A\setminus B$ and $K=G\setminus J$, the gain of
their union can be taken to be the larger of $A,G$.
\end{lemma}

\begin{proof}
Suppose $G\subseteq A$, since the gains intersect. If $K$ misses $B$, then
$K\subseteq R$. Otherwise $B$ meets $G$ but does not contain $G$, because $K$ also
meets $R$. Thus $B\subseteq G$ and
\[
                    R\cup K=A\setminus(B\cap J).
\]
By laminarity the intersection is empty or a member of the hierarchy. Induct along
any connected growth order.
\end{proof}

\begin{lemma}[Last enlargement]\label{lem:last}
Suppose $C=R\cup K\subsetneq V$, where $R,K$ cross and both have representations as
in Lemma~\ref{lem:union}. In every witnessing hierarchy with $L(C)=V$, at least one
of
\begin{equation}\label{eq:last}
                    V\setminus(R\setminus K),\qquad
                    V\setminus(K\setminus R)
\end{equation}
is a clade. Both candidates are proper refinements.
\end{lemma}

\begin{proof}
With the notation and order of Lemma~\ref{lem:union}, the larger gain $A$ covers
$C$, so $A=V$. Then $B=V\setminus R$ meets $K$ and $B\cap J=V\setminus
C\ne\varnothing$. Since $K\setminus R$ is in $B$ and outside $J$, laminarity gives
$J\subsetneq B$. Thus $J=V\setminus C$ and $G=K\cup J=V\setminus(R\setminus K)$. The
reverse gain order gives the other option. Each candidate omits a nonempty
difference and includes the intersection and the nonempty outside.
\end{proof}

For example, let $V=12345$, $R=123$ and $K=34$. A hierarchy
unable to group $1234$ must group $345$ or $1235$. The number of
steps previously used to build $R$ does not enter the list.

\begin{lemma}[A least clade cannot be cut from outside]\label{lem:apart}
If $X$ is nonempty, no support disjoint from $X$ can cross $L(X)$. In particular a
connected collection of supports disjoint from $X$ that meets $L(X)$ is entirely
inside it.
\end{lemma}

\begin{proof}
By~\eqref{eq:cladeforce}, a crossing would give a loss $L(X)\setminus S$ strictly
inside $L(X)$ containing $X$. This contradicts the definition of $L(X)$. Propagate
containment along intersections.
\end{proof}

The \emph{support components} are the components on $V$ of the
hypergraph of live supports. Include isolated children. Pins do
not contribute edges.

\begin{lemma}[Closed pair of components]\label{lem:closedpair}
If there are at least three support components in a feasible local problem, there
are two whose union contains every post-loss pin of every support in those two
components. Any such union passes closure. If there are exactly two components, at
least one of them is a clade in a witnessing binary hierarchy.
\end{lemma}

\begin{proof}
Work in a binary refinement of a local solution. Choose a pair of components
$C_1,C_2$ minimizing by inclusion $L=L(C_1\cup C_2)$. Any other component meeting
$L$ lies wholly inside it by Lemma~\ref{lem:apart} with $X=C_1\cup C_2$. Suppose $L$
contains at least three components. If one meets both children of $L$, connectivity
gives a support $S$ in that component meeting both children. Its gain must contain
$L$. Since $S$ is strictly inside $L$, a gain extending strictly above $L$ would
have a loss crossing $L$. Thus its gain equals $L$ and its loss $L\setminus S$ is a
smaller clade grouping at least two other components, impossible. If no component
meets both children, two components fit together in one child, again impossible.
Therefore $L=C_1\cup C_2$. Every support there is strictly inside $L$,
so~\eqref{eq:pin} proves the post-loss assertion. Conversely such a union crosses no
support and passes~\eqref{eq:pin}, which suffices. With at least three components
this is a proper refinement.

With two components their joint container is $V$. If a component meets both
children, the same connectivity argument gives a support spanning the children,
whose loss contains the other component. If both components span the children, both
corresponding gains are $V$. The losses are complements of two disjoint nonempty
supports. They cannot be nested. For disjointness the two supports would have to
cover $V$, hence equal the two components, so the losses are themselves the two
component clades. Otherwise some component lies inside one child. For such a
component $C$, the least clade $L(C)$ is proper and cannot meet the other component
by Lemma~\ref{lem:apart}, so it equals $C$.
\end{proof}

\begin{proposition}[Three candidates]\label{prop:three}
At an active node of arity $d$ with $p\ge1$ unresolved columns one can list at
most three proper refinements in $O(dp)$ time and words. If the
instance is feasible, at least one of them passes closure.
\end{proposition}

\begin{proof}
If a support misses just one child, return its forced clade.
Otherwise, with at least three components choose a pair as in
Lemma~\ref{lem:closedpair}, returning an empty list if none exists.
For this test draw an arc from a component to each other component
reached by a post-loss pin of one of its columns. A pair with no
arc leaving it consists of two sinks, a vertex with a unique target
and that sink, or two mutual unique targets. With two components
of size at least two offer both by the same lemma.

It remains to consider a connected hypergraph or a nonsingleton
component and one isolated child. Start with a largest support $M$.
Starting with $M$, take a sequence of supports covering its component,
each subsequent support meeting the preceding union. Repetitions
are harmless and some supports may be omitted. Mark each position by the index of the first
support covering it.

In the connected case, let $T$ be the step with the largest first
index, so that it is the first step to cover the last missing positions.
Let $C$ be the union strictly before that step, and put $D=V\setminus C$
on the child set $V$. If $|D|\ge2$, offer $D$ and $V\setminus T$,
identifying a step with its support. Indeed $D\subseteq T$ and $T$
meets $C$. If $D$ is absent from a witnessing hierarchy, its least
container meets the connected union $C$ and contains all of it by
Lemma~\ref{lem:apart}. The gain of $T$ is then $V$, giving the second choice.
Both choices are proper refinements since $|C|\ge |M|\ge2$
and $|T|\le d-2$.

Otherwise $|D|=1$. In the case with an isolated child take $C$ to be
the entire nonsingleton component, so again just one child is outside.
A last strict enlargement $C=R\cup K$ exists because $|M|\le d-2$.
The index of $K$ is the largest first index on $C$. The sets $R,K$
cross, since $K$ adds a row, meets $R$, and $|K|\le |M|\le |R|$.
Here $R$ is a connected union and is representable by Lemma~\ref{lem:union}.
Offer $C$ and the two clades in~\eqref{eq:last}. If $C$ is absent, $L(C)=V$,
so Lemma~\ref{lem:last} applies. The rows first covered at the enlargement give
$K\setminus R$, and $C\setminus K=R\setminus K$. This construction
requires no repeated copying of the growing union.

On a feasible input at least one candidate thus passes closure.
For the stated cost, scan the incidence lists for supports and pins
once to compute components and external targets. A traversal of
the support incidence lists from $M$ gives the required order.
During the traversal record first indices when scanning each new
support. This takes $O(dp)$ time, including the final scan to
recover the candidate sets.
\end{proof}

\subsection{A bounded number of rounds}\label{sec:rounds}

Start with the top and the singletons and close the prescribed
clades. In a \emph{layout} compute the locations of all live columns
and their projections to the children, retiring the trivial pairs
above. One postorder traversal per column suffices. Sum its support
and pin indicators and find the first node containing all of $T_i$.
Keep indices for the gain and loss of each answered column, with a
null index for an absent event.

\begin{lemma}[Local profiles]\label{lem:profiles}
At a node with $p>0$ live columns in a feasible layout the children
have at most $2p+1$ distinct binary profiles on these columns.
Grouping all equal profiles is safe simultaneously at all such nodes.
\end{lemma}

\begin{proof}
The local certificate is necessary by Lemma~\ref{lem:one}. Its realization for those
$p$ columns has at most $2p+1$ vertices and hence at most that many binary profiles.
To group a class of children, insert their union as a clade. For every assigned
column the class is entirely in the support or entirely outside it. It cannot cross
a support or strictly contain a nonempty support. The new groups are disjoint at a
node, and grouping at other nodes is allowed by locality. Thus all insertions pass
with no new forcing and preserve feasibility by Lemma~\ref{lem:one}. A new group has
no further unresolved problem within it for the columns assigned at this node.
Problems inside its original children remain separate. If an assigned column's
$S_i\cup P_i$ fits inside a group, then its support is that entire group and it has
no post-loss pins. It is solved there.
\end{proof}

Use this reduction \emph{once} after the first layout. Give all children initial
class number zero. For each assigned column replace a class number $c$ by the
compressed index of $2c+\xi$, where $\xi$ is its support bit, using a zeroed or
sentinel-filled array of size at most $2d$. A left-to-right scan assigns consecutive
numbers on first occurrence. This deterministic partition uses $O(dp)$ time for that
node. Reject if the bound of Lemma~\ref{lem:profiles} fails and otherwise insert the
groups.

Let the initially active nodes have counts $p_H,d_H$, and let $g_H$ be their numbers
of distinct profiles. Then
\[
 \sum_H p_H\le m,\qquad \sum_H d_H\le 2n-2,\qquad
 \sum_H g_H\le\min(2n-2,3m).
\]
The middle inequality counts edges of the hierarchy. Each nontrivial group is
converted to a full row vector by propagating marked children down the tree. Prepare
all vectors against the same initial layout. There are at most $3h$ vectors, so this
uses $O(nm)$ time and space. No grouping is needed when a node has no live columns.

After grouping, every subsequent refinement arising from one initially active node
is a union of its $g_H$ blocks, by locality, including all consequences of closure.
No trial is needed inside a new homogeneous group. At most $g_H-2$ further clades
are possible at that node when $g_H\ge2$, by the binary tree size bound on $g_H$
leaves. When $g_H=1$ the contribution is zero. Refinements within an original child
have their own accounting. Thus there are at most $\min(n,3h)$ successful trials,
and at most one last unsuccessful round. This argument uses no feasibility
assumption after the profile test has passed.

In a round, recompute the layout, choose any active node, and test
the candidates of Proposition~\ref{prop:three} as unions of its child
blocks. Commit a passing closure, rejecting if none passes.
The proposition and Lemma~\ref{lem:one} prevent rejection on feasible
inputs. If no active node remains, every column has a legal pair in
one hierarchy. This stopping rule certifies acceptance on arbitrary
inputs. It does not require a binary endpoint.

\subsection{Linear work for a complete trial}\label{sec:counts}

We give details since a linear scan of the matrix \emph{per inserted
clade} would be too expensive. Let $n\ge2$ and put
$\beta=1+\lfloor\log n\rfloor$, $g=\lceil m/\beta\rceil$.
One word holds indicators for up to $\beta$ columns.
For every nonroot node keep the OR of its descendant support
indicators and the OR of their pin indicators. A node keeps its
leaf set when reparented. Only a new node needs new summaries.

For a live column maintain an owner $H$ where $S_i$ is a union of
children and $P_i\subseteq H$. Initially use the top. The owner
may lie above a child equal to $S_i$ with $P_i=\varnothing$, a
case resolved at the next layout. The locality argument still applies.
Test a proposed vector by the postorder insertion test of
Section~\ref{sec:extension}, now on $U$ without complementation.
Ignore empty and duplicate clades. At a genuine insertion of $D$
below $H$, let $I$ be the selected children and $J$ the others.
For each column owned by $H$, let $x,y$ count children meeting its
support in $I,J$ respectively and $p,r$ those meeting its pin set.
\begin{enumerate}
\item If $x=0$, or $y>0$ and $x=|I|$, keep $H$.
\item If $x>0$ and $y=0$, move to $D$ unless there is an outside
post-loss pin ($r>0$ in the post-loss case). With such a pin reject
if $x<|I|$, and otherwise keep $H$. The latter is exactly $S_i=D$.
\item For $0<x<|I|$ and $y>0$, reject if $p>0$ in the pre-gain
case or $r>0$ in the post-loss case. Otherwise mark the crossing and
queue $(i,D)$. On removal from the queue form and insert
$D\cup S_i,D\setminus S_i$ and record the two indices.
\end{enumerate}
These are precisely the crossing and strict-containment tests.
All owners retained or changed satisfy their invariant. With
$S_i=12$ and $P_i=3$ on four children, inserting $12$ keeps the
owner at the top. Inserting $123$ next moves it, whereas $124$
rejects.

\paragraph{Exact population counts.}
For $m\ge\beta$ store the child counts of both predicates at each
internal node in $\beta$ bit planes per group. Plane $j$ gives the
$j$th binary digit of every count in that group. To count $k$
indicator words, initially of weight one, repeatedly replace three
words $a,b,c$ of equal weight by
\[
    a\mathbin{\bits}b\mathbin{\bits}c,\qquad
    (a\land b)\lor((a\mathbin{\bits}b)\land c)
\]
of that weight and twice that weight respectively, operating bitwise.
Each replacement preserves every column sum and removes one word.
At each weight combine the at most two remaining words with a carry
from below by the same formula, using zeros for missing words.
Emit the low plane and advance. At most $k$ reductions and $\beta$
plane steps suffice, since $n<2^\beta$. Ripple addition or subtraction
takes $O(\beta)$ per group. OR over the planes tests nonzero, and
OR over their exclusive differences with the broadcast digits of
$|I|$ tests inequality. The resulting flags take one bit test per
column.

Count the shorter list, subtract from the old totals for the other,
and store the counts for $I$ at $D$. Replace the old totals at $H$
by the counts for $J$ plus the nonzero indicators for $I$. Ancestors
need no change. When $m<\beta$, use the same population primitive on both
lists in a single group in $O(n+\beta)$ and omit stored count planes.

\begin{lemma}[Shorter lists]\label{lem:short}
In any growing hierarchy on $n\ge2$ leaves,
$\sum\min(|I|,|J|)\le2(n-1)\log(n-1)$.
\end{lemma}

\begin{proof}
At a node of degree $d$ put $d-1$ tokens. Their total is $n-1$. A new node groups
$a=|I|\ge2$ children and leaves $c=|J|\ge1$ others. The old node's tokens split into
pools of sizes $a-1$ and $c$. Assign the tokens arbitrarily to these pools. Charge
the smaller pool, since $\min(a,c)\le2\min(a-1,c)$. A charged token enters a pool at
most half the previous size and pools never merge. Each token is charged at most
$\log_2(n-1)$ times. This argument counts children. Counting underlying rows instead
would allow the same outside rows to be charged repeatedly when a chain of larger
and larger clades is formed.
\end{proof}

\paragraph{Trials, initialization and output.}
A trial copies the parent, owner and answer arrays and the pointers
to immutable summaries and planes in $O(n+m)$ time. Replace changed
arrays by fresh ones. Queue entries share immutable source vectors.
Only a winning copy persists. One seed and at most $2m$ forced
attempts cost $O(nm)$ for tree tests and full vector construction,
including duplicates. At most $n$ genuinely new clades require
dispatch over all $m$ columns. In the wide case the counting time is
\[
       O\big(g\sum(\min(|I|,|J|)+\beta)\big)
         =O\big(g(n\log(n+1)+n\beta)\big)=O(nm).
\]
In the narrow case the direct sums fit the tree charges. For
initialization apply the same argument to one history of $q$
prescriptions, at most $3h$ profile groups and at most $2m$ forced
attempts. This costs $O(nq+nm)$. The input, layouts, queues and
vectors take $O(nm)$ words, as do the summaries and all wide-case
planes since $ng\beta=O(nm)$ there. Only a constant number of
copies coexist.

The $O(h)$ rounds, each with one $O(nm)$ layout and at most three
full trials, give the intermediate bound $O(nmh+nq)$. For output
group gains and losses by node in two scans. Starting at the zero
root, visit parents first, appending each node's events in order
to its parent's endpoint. A leaf's endpoint is its placement.
This costs $O(n+m)$ time and words. The hierarchy before contraction
also certifies the prescriptions.

\subsection{Two intervals from one outgroup}\label{sec:one-linear}

A trial need not run to completion, but every round still needs a
layout. Constructing one in $O(n+m)$ time calls for an order that
works at every subsequent refinement.

Ignore the pins and the prescriptions and prepend one all-zero row.
Run Theorem~\ref{thm:unrooted} on these $n+1$ rows without split prescriptions.
A directed witness gives an unrooted witness for the enlarged matrix
by placing the new row at the root and identifying states 0 and 2.
Rejection is therefore sound. Conversely, root any returned tree at
the new row. In each nonconstant coordinate the connected one-region
has a unique incoming edge. The root already occupies a zero component,
so there is at most one outgoing edge from this region towards zeros.
These edges give a gain and a possible loss. Constant zero coordinates
can be made uniform. Deleting the extra observation leaves a witness
for the unpinned rows.

In a depth-first traversal, list the observations at a vertex together
on entering it, omitting the extra row. A descendant set is an interval
of this order even for coincident or internal observations. Consequently
each $S_j$ is the union of at most two intervals. Record them as half-open
intervals by a dense scan. Only this order is retained. The tree sought
with pins need not refine the tree that supplied it.

\paragraph{Batch projection.}
Initialize the directed hierarchy, close the prescriptions and perform
the single profile grouping of Section~\ref{sec:rounds}. Use this hierarchy throughout.
In each new layout, each child is represented by its minimum row rank.
Bucket nonroot nodes by minimum rank in a postorder traversal. At rank
$t$ first answer every interval endpoint of rank $t$, then append
the children of rank $t$ to their parents' lists. An endpoint of a
live column owned by $H$ is answered by the current length of the list
at $H$. This is exactly the number of children of $H$ with minimum
rank strictly less than $t$. Include the final endpoint after the last
row. The support is a union of children, so the projected intervals
are exact. Discard empty runs and coalesce adjacent ones. Pins use the stored child summaries. A child need not carry its pin at the
representative row. Test the trivial cases of Section~\ref{sec:candidates}
using interval lengths, the global post-loss count and the pin
summary of a possible missing child. If $T_i$ fits in a single child,
then $S_i$ is that entire child and there is no post-loss pin, a case
just retired. Thus the owner of each remaining column is the least current
container of $T_i$.
Group the live columns by owner. The layout takes $O(n+m)$ time
including the endpoint queries at all nodes.

\paragraph{A sparse graph for the growth order.}
At a node on $d$ children, write $p$ for the number of live columns.
Make a graph on the ordered children, labeling each edge by a
support containing its endpoints. Join consecutive positions in each
run, keeping just one label per consecutive pair. To do this in one
sweep, store at each left endpoint a furthest right endpoint with a
witness column. Use the furthest endpoint seen so far while it extends
strictly past the next position. For a two-run support join its two
first positions as well. Each support induces a connected subgraph
and each edge belongs to its label. Thus the graph has precisely the
support components, including isolated children. Its size and
construction cost are $O(d+p)$.

When growth is needed in Proposition~\ref{prop:three}, start with a largest
support $M$. Traverse its component from any vertex of $M$,
appending the label of each discovery edge. The previously visited
endpoint is already covered, and every discovered vertex is covered
by the new label. This gives the required order up to exhaustion of
the component, with at most $d$ entries including $M$. Only the last
two strict enlargements can be needed. Their indices are the last
two distinct first indices, omitting the initial index.

\paragraph{First indices in linear time.}
Process the runs in sequence order. Partition the $d$ positions into
blocks of $\lambda=1+\lfloor\log_2 d\rfloor$ successive positions
and store the still unmarked positions of each block as one word.
For a visited block intersect that word with the run mask, enumerate
and clear the resulting bits and record their first indices. Isolate
a lowest bit by $x\mathbin{\&}(-x)$ in unsigned arithmetic. The
index lookup for powers of two takes a table of size
$2^\lambda\le2d$, initialized in $O(d)$ time.

A successor structure skips exhausted blocks. Give each block and
a final sentinel its own set, recording the largest member of each
set. When block $i$ becomes empty, unite its set with that of $i+1$.
The sets are intervals whose last block is the only unexhausted
one, or the sentinel. The largest member of the set of $i$ is thus
the next usable block at or after $i$. For a run begin with this
query at its first block and after each visit query the following
block. Each run visits at most two boundary blocks plus blocks it
exhausts. There are $O(d+p)$ visits, finds and bit reports altogether.

For completeness, with $B=\lceil d/\lambda\rceil+1$ sets initially,
union by size and full path compression cost $O(d+p+B\log B)$ here.
Give each root the rank $\lfloor\log_2(\text{size})\rfloor$, freezing
this rank when it becomes a nonroot. Ranks strictly increase on
parent paths, since a losing root joins a set at least as large.
During a find, except for the last edge, redirecting each visited
node to the root strictly increases its parent's rank. This happens
$O(\log B)$ times per node. The last edges cost one per find.
Since $B\log B=O(d)$, the time is $O(d+p)$.

\subsection{Counting target components once}\label{sec:pinindex}

The order gives no control over the positions of the pins. For
post-loss pins, the closed-pair test needs only to distinguish
zero, one and several external targets. The difficulty is that
many pins of a column can have the same target.

Call each persistent nonroot node index an item. It can change
parent, but its indicator $e_j(v)$ of meeting $P_j$ never changes.
Partition these items first by parent and, in a second partition,
by support component within parent. Include isolated children.

\begin{lemma}[Refinement on old items]\label{lem:items}
Between consecutive committed layouts, neither partition merges items from different
old groups. New items can join existing groups.
\end{lemma}

\begin{proof}
For parent groups, each elementary insertion replaces some siblings by a new parent,
leaving them together under it. For components consider one elementary insertion
grouping siblings $I$ below an old node $H$. At the new node, live columns come only
from $H$, and their supports were entirely in $I$. Every connection between members
of $I$ is therefore within an old component. At $H$ the surviving supports either
miss $I$ or contain all of it, since crossings are removed by forcing. If the new
item lies on a support connection at $H$, replace it along that connection by any
one fixed member of $I$. All supports using that item contained this member before
insertion. Thus no two old components have been connected. All other sibling groups
stay unchanged. This reasoning applies to the live columns at each insertion, with
queued crossings already removed. Resolving additional trivial columns can only
delete connections. Iterating proves the claim for the layout snapshots.
\end{proof}

Use these components even at inactive parents. For a component
$C$ at parent $H$ and a column $j$ define
\[
 a_{Cj}=\sum_{v\in C}e_j(v),\qquad b_{Cj}=[a_{Cj}>0].
\]
Give each current component a distinct positive label $c(C)$.
At each parent maintain two arrays
\[
 D_{Hj}=\sum_{C\text{ at }H} b_{Cj},\qquad
 R_{Hj}=\sum_{C\text{ at }H} c(C)b_{Cj}.
\]
Each component contributes at most once, however many of its
children carry pins. For a column $j$ whose support lies in $C$, subtract
$b_{Cj}$ and $c(C)b_{Cj}$ respectively. An external count of zero
means no target. At one the remaining sum is the target label.
At two or more this column rules out every closed pair containing
that source. Combine these answers over the columns of each
source. The three cases in Proposition~\ref{prop:three} implement
the test of Lemma~\ref{lem:closedpair} in $O(d+p)$ time.

\begin{lemma}[Changes to component counts]\label{lem:pin-vector-edits}
Over all committed layouts the component contributions to the
parent arrays require only $O(n)$ insertions and deletions of
whole vectors.
\end{lemma}
\begin{proof}
Count the initial layout after profile grouping once, at most
$2n-2$ contributions. By Lemma~\ref{lem:items} old items from
distinct components never merge.
The largest old fragment of each component inherits its label,
breaking ties by index. All other fragments and groups consisting
only of new items receive fresh labels. No old item disappears,
so the number of components never decreases. There are at most
$2n-2$ labels over the entire computation. In particular only
$O(n)$ old components split, counting each split when it occurs.
Old components receiving new items account for another $O(n)$
changes, by charging the births.

It remains to count changes of parent. A round acts at one old
parent $H$. All forced sets there are unions of its original children.
By locality no old sibling list at any other parent changes. If
$H$ had at most two components, at most two old components can
send items to new parents. If it had at least three, no support
misses just one child, and the seed groups exactly two whole
components. It crosses no live support and passes the pin test,
so it generates no forced cut. Again at most two old components
send items to new parents. There are $O(n)$ successful rounds.
Unchanged groups at unchanged parents keep their contributions.
Deleting each affected old contribution and inserting each affected
new one now gives the bound. This argument allows other components
to split when columns retire.
\end{proof}

\paragraph{Maintaining the zero tests.}
Let $\beta=1+\lfloor\log_2 n\rfloor$ and $g=\lceil m/\beta\rceil$.
If $m<\beta$, recompute every component's pin OR in one pass over
the items in each layout, at cost $O(n)$ per layout. Only changed
groups update the parent arrays. For $m\ge\beta$, store $a_{Cj}$
in $\beta$ bit planes per group of $\beta$ columns. Their OR gives
all $b_{Cj}$ in the group. The population primitive of Section~\ref{sec:counts}
counts a batch of $k$ item words in $O(k+\beta)$ operations per
column group. Subtraction and addition of plane vectors take
$O(\beta)$ operations per group.

Find inheriting fragments by counting old members at each new group
in a scan of the items. For an inherited array subtract the batch
of old items sent elsewhere and add the batch of arriving new items.
For a fresh array count its entire membership. A moved old item is
therefore counted at most twice in these batches. If $J\le2n-2$
is the final item count, the potential
$\sum_C |C|\log_2 |C|$ decreases on fragmentation by at least the
number of old items outside the largest fragments, since each such
item enters a group of at most half the old size. Count the initial
items as births from the empty partition. Each birth
increases it by at most $\log_2 J+2$. Thus the total number of
batched items is $O(n\log(n+1))$. By Lemma~\ref{lem:pin-vector-edits} there are
$O(n)$ batches, so the total population cost is
\[
 O\big(g(n\log(n+1)+n\beta)\big)=O(nm).
\]
The arrays $D,R$ take $O(m)$ time per changed contribution,
including initialization at a new parent.
Store their entries in separate words. Their magnitudes are at most
$(2n)^2$. All arrays together use $O(nm)$ words. Update them only after
committing a closure.

\subsection{Budgeted closures and total cost}\label{sec:compact}

For each round run at most three seeds from the same base with
initial budget $n+m$. Charge $n$ before each insertion attempt,
including duplicates. After the tree test but before population
counts charge $m$ for a new clade and, in the wide case, an
additional $g\min(|I|,|J|)$. If a charge would exceed the budget,
stop this copy as unfinished. Discard conflicts, double the budget
for unfinished seeds and adopt the first success. Reject if no seed
remains. Even an interrupted copy fits its budget up to a constant,
including the initial fork and possibly one extra vector construction.

For a winning debit $c$ the final budget is at most $\max(n+m,2c)$
by determinism. Summing the budgets geometrically over at most three seeds
gives less than six times this last budget in charges. For a terminal failure substitute the largest
complete losing debit, which is $O(nm)$ by Section~\ref{sec:counts}.
The winners over the whole computation form one increasing history.
Together they use at most $\min(n,3h)$ seeds, $2m$ forced attempts
and $n$ new clades. Lemma~\ref{lem:short} applies once to the
whole history. Thus all winners together cost $O(nm)$, and so do
all trials since $(1+3h)(n+m)=O(nm)$.

The outgroup call costs $O(nm)$, and the initial closure and
profile grouping cost $O(nm+nq)$. The $O(n+m)$ layout and candidate
work per round sums to $O(nm)$, apart from the $O(nm)$ total for pin
updates. Including the output step of Section~\ref{sec:counts} gives
the time and space in the one-sided part of Theorem~\ref{thm:directed}.

If $n=0$
use the root alone. For $n=1$ place the single row after a gain for
each one and a gain followed by a loss for each post-loss pin on
one path. All clade prescriptions on at most one row are automatic.
For two rows all subsets belong to a common hierarchy. If $m=0$
still test the prescribed clades for laminarity. With a zero
dimension $O((n+1)(m+q+1))$ time and $O((n+1)(m+1))$ working
words suffice. For one column without prescriptions take $B=P$ and
$A=S\cup P$. With prescriptions the tests still apply.

\paragraph{Dense probes.}
Take distinct rows $a,b$ and $n-2$ other rows. In the pre-gain
problem give the first column support $ab$ and pin every other
row pre-gain. In each of $m-1$ more columns use support $a$ and
pin $b$ pre-gain. The supports are laminar. Changing a free $x$
to one in any later column forces crossing gains $ab,ax$ on the
restriction to $a,b,x$.

For post-loss pins use support $b$ with $a$ pinned post-loss,
then $m-1$ copies of support $a$ with $b$ pinned post-loss. Use
the gain $ab$ and singleton losses. Changing any free $x$ in a
later column to a post-loss pin gives the three-row obstruction
proved in Section~\ref{sec:smallpins}. In either language each of
$(n-2)(m-1)$ single changes alters the answer, so every one of
these entries must be read on the original input. This is
$\Omega(nm)$ for $n\ge3,m\ge2$.

\section{Mixed pins and the two hardness reductions}\label{sec:mixed}

\subsection{A mixed obstruction on four rows}

In the order $(S_i,P_i,F_i)$ take the two columns
\[
                 (2,4,\varnothing),\qquad (3,2,1).
\]
Without prescriptions the pairs $(24,4)$ and $(234,24)$ give a
certificate. Prescribe the clade $14$. Neither singleton support
crosses it and~\eqref{eq:pin} imposes no condition. Each column
separately can respect $14$, using $(124,14)$ for the first or
$(23,2)$ for the second.

In a joint certificate the first gain contains $2$ and $4$, so it
must contain $14$. The second gain contains $2$ and $3$ but excludes
$1$. It meets the first gain and cannot contain it, so it lies inside
it. The first loss therefore contains $1$ and $3$ but excludes $2$.
It crosses the second gain. This disproves the extension equivalence
for mixed pins even if the tests are augmented by checking each column
separately.

Even one pin per column suffices. Take
$(1,4,\varnothing),(12,\varnothing,3)$, with pairs $(14,4),(124,4)$.
Prescribing $34$ passes both closure tests. The first gain must
contain $134$. The second contains $12$ but misses $3$, so is
inside the first. The first gain is therefore universal, with loss
$234$. The second gain must contain that loss since it meets it
and contains $1$, contradicting the pre-gain pin.

\subsection{A path encoding of satisfiability}

When a gain occurs off a designated root path, two rows pinned
below its loss must leave the path at the same vertex. We first use such
columns to encode clauses. We then separate their pins in two different ways.

We reduce from \sat{} with three literal positions per clause,
allowing repetitions~\cite[Problem~LO2]{gareyjohnson}.
Repeating a literal pads a shorter nonempty clause, and adjoining
a tautology on a fresh variable ensures that there is at least one
clause.

\paragraph{Path projections.}
Designate a row $t$ observed as binary zero in every column. Let $L$
be the path from the root to its placement. For a row $u$, let
$\pi(u)$ be the last common vertex of its root path and $L$. Write
$<$ for strict order on $L$ starting at the root.

\begin{lemma}[Path projection]\label{lem:path}
If $t\in B_i$, both events of $i$ lie on $L$. Every row in $F_i$
projects strictly before every row in $S_i$, and every row in $P_i$
strictly after every row in $S_i$. All rows projecting between two
state-one projections, including ties at the endpoints, have state~1.
If $t\notin A_i$, all rows in $S_i\cup P_i$ have the same projection.
\end{lemma}

\begin{proof}
In the first case the path to $t$ uses both events, leaving none on
any branch off $L$. Each row thus has the state of its projection,
and the states along $L$ occur in order $0,1,2$. In the second case
the gain, if present, enters a subtree disjoint from $L$. All its
descendants project to the same vertex. Without a gain the set
$S_i\cup P_i$ is empty. Both arguments are coordinatewise and
require a binary zero at $t$ only in the column under discussion.
\end{proof}

\paragraph{Base construction.}
Let the formula have $v$ variables and $c$ clauses. In addition to
$t$, give variable $i$ two signed rows $b_i^+,b_i^-$. Write $b(\ell)$
for the row with the variable and sign of a literal $\ell$.
For each clause introduce eight private rows
\[
                z_0,\quad w_0,w_1,w_2,w_3,\quad z_1,z_2,z_3.
\]
We suppress the clause index for these rows and the literals
$\ell_1,\ell_2,\ell_3$ of that clause. Write $K$ for the set of all
$8c$ clause rows and put
\[
                 K_i=K\cup\bigcup_{h>i}\{b_h^+,b_h^-\}.
\]
Use two columns per variable and four per clause as follows. All cells
outside the three specified sets are free zeros.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Column & Support $S$ & Post-loss $P$ & Pre-gain $F$ \\
\midrule
Variable $i$, sign $\epsilon\in\{+,-\}$ &
$K_i\cup\{b_i^\epsilon\}$ & $\{t\}$ & $\varnothing$ \\
Clause $(\ell_1,\ell_2,\ell_3)$ & $\{z_0\}$ & $\{t,w_3\}$ & $\{w_0\}$ \\
Position $j\in\{1,2,3\}$ & $\{z_j\}$ & $\{w_{j-1},w_j\}$ &
$\{b(\ell_j)\}$ \\
\bottomrule
\end{tabular*}
\end{center}
The base matrix has dimensions $(1+2v+8c)\times(2v+4c)$. In every column the
three sets are pairwise disjoint, $S_i\ne\varnothing$,
$1\leq |P_i|\leq2$ and $|F_i|\leq1$.

A position whose gain is off $L$ forces equal projections for its
two adjacent $w$ rows. The clause column separates the ends of this
chain. For example, when position~2 certifies a clause, put its
gain and loss on $L$. We can then place $w_0,w_1$ on one branch
before the clause gain and $w_2,w_3$ on another after the clause
loss. The loss of position~2 must precede both branches, and the
pre-gain pin forces its signed row to occur even earlier.

\begin{lemma}[Base reduction]\label{lem:base}
The base matrix has a directed witness if and only if the formula
is satisfiable.
\end{lemma}

\begin{proof}
\emph{From a witness to an assignment.}
Both columns of each variable have $t$ pinned post-loss.
By Lemma~\ref{lem:path} their bits depend only on projection.
In the order of the two signs, $b_i^+$ has pattern $10$, $b_i^-$
has $01$, and every row in the nonempty set $K_i$ has $11$.
Different patterns cannot tie. Suppose $\pi(b_i^+)<\pi(b_i^-)$.
A row of pattern $11$ before $b_i^+$ would put $10$ between two
ones in the second column. One after $b_i^-$ would put $01$ between
two ones in the first column. Both contradict the interval property.
Thus every $11$ projects strictly between the signed rows.
Interchanging the signs gives the other case.

Set variable $i$ true precisely when $\pi(b_i^+)<\pi(b_i^-)$.
Since $K\subseteq K_i$, a literal is true precisely when its signed
row precedes all clause rows in projection. A false literal follows
all of them.

For a clause, Lemma~\ref{lem:path} gives
$\pi(w_0)<\pi(z_0)<\pi(w_3)$. If none of its position gains lies on
$L$, the same lemma gives $\pi(w_{j-1})=\pi(w_j)$ for all three
positions, a contradiction. Choose a position $j$ with gain on $L$. Its loss
must also lie on $L$, since $t$ is binary zero. Its pre-gain pin implies
$\pi(b(\ell_j))<\pi(z_j)$. As $z_j$ is a clause row, this literal
is true. Every clause is satisfied.

\smallskip
\noindent\emph{From an assignment to a witness.}
For each variable let $e_i$ be the signed row of its true literal
and $g_i$ the other signed row. Name their variable columns accordingly.
Choose one true position $k$ for each clause. Begin at an all-zero
root and use one edge per event, inheriting every other state. The main path is
built in three stages.
\begin{enumerate}
\item In increasing order $i=1,\ldots,v$, gain the column of $e_i$,
place $e_i$, then gain the column of $g_i$. All variable columns
are now active.
\item For each clause in turn, gain its position $k$, place $z_k$
and lose that position. Attach the early branch at this vertex.
Continuing on the main path, gain the clause column, place $z_0$,
lose the clause column and attach the late branch.
\item In decreasing variable order lose the column of $e_i$, place
$g_i$, then lose the column of $g_i$. Place $t$ at the final vertex.
\end{enumerate}
The early branch carries the positions $j<k$ and the rows
$w_0,\ldots,w_{k-1}$. The late branch carries the positions $j>k$
and $w_k,\ldots,w_3$. On each branch process its positions in
increasing order, gaining the position, placing $z_j$ and losing
the position. Place all its $w$ rows together at the endpoint,
using the attachment vertex if the branch has no events.

For variable $i$, both signs are active on $K_i$ by the reversed
order of the final stage. Rows of variables $h<i$ occur before
both gains or after both losses. Each of $e_i,g_i$ sees only its
own sign active, and $t$ sees both losses. The clause column is
active only at the observation $z_0$, with $w_0$ before its gain and
$w_3,t$ after its loss. Position $k$ is active only at $z_k$.
Its two required $w$ rows lie below its loss, and its true signed row
was placed before its gain. For each unchosen position the two
required $w$ rows are at the end of its own branch. No variable row
descends from a gain on this branch, and the only observed one for
that position is $z_j$. Thus all specified and free cells have
allowed states. The tree uses exactly $2m$ single-event edges.

Unchosen positions need not be false. Repetitions use the same
signed row but distinct position columns, and complementary literals
use opposite signed rows. Both directions therefore apply to arbitrary
clauses in the stated convention.
\end{proof}

\subsection{One pin per column and at most one per row}

Splitting pins naively need not preserve the gain. On the
three-row binary hierarchy with cherry $23$, the copies
$(1,2,\varnothing),(1,\varnothing,3)$ can use $(123,23),(1,\varnothing)$.
The single column $(1,2,3)$ would require the missing clade $12$.
An extra supported row makes the comparison compulsory.

\begin{lemma}[Nested supports]\label{lem:nested}
In any directed certificate, $\varnothing\ne S\subsetneq S'$
implies $A\subseteq A'$ for the corresponding gains.
\end{lemma}

\begin{proof}
The gains meet on $S$. If $A'\subsetneq A$, the loss $B=A\setminus S$
meets $A'$ on $S'\setminus S$ and misses all of $S$ in $A'$.
Laminarity forces $B\subseteq A'$, hence $A=S\cup B\subseteq A'$,
a contradiction. Equivalently, apply~\eqref{eq:pin} with $D=A'$.
\end{proof}

For each of the $4c$ clause and position columns
$(\{z\},\{p,q\},\{f\})$, add a private row $z'$ to $K$. Thus every
new row belongs to both signed supports for every variable.
Replace the column by the following three in the order shown,
with all unspecified cells free zeros.
\begin{equation}\label{eq:onepin}
 (\{z\},\{p\},\varnothing),\qquad
 (\{z\},\{q\},\varnothing),\qquad
 (\{z,z'\},\varnothing,\{f\}).
\end{equation}
The variable columns keep their sole pin $t$ after the loss. The new
matrix has nonempty supports and exactly one pin in each column.
Its dimensions are
\[
                 n_0=1+2v+12c,\qquad m_0=2v+12c.
\]

\emph{Recovering the base certificate.}
In any certificate the first two gains in~\eqref{eq:onepin} share
$z$, so they are comparable. Keep a larger one $A^*$ and its own
loss $B^*$. Both $p$ and $q$ lie in $A^*$ and differ from $z$,
so both lie in $B^*$. By Lemma~\ref{lem:nested}, $A^*\subseteq A_3$
where $A_3$ is the third gain. Hence $f\notin A^*$. Keep the variable
pairs and one retained pair per triple, and intersect all these sets
with the original row set. Restriction preserves laminarity and set
differences, and restores the original variable supports. The
result is a certificate for the base matrix, so
Lemma~\ref{lem:base} gives a satisfying assignment.

\emph{Realizing the private rows.}
In the tree of Lemma~\ref{lem:base} each replaced column has
consecutive gain and loss, with only $z$ between them and no branch
there. Put the following block in their place, where signs denote
events of the three copies in~\eqref{eq:onepin} and brackets denote
placements.
\[
           +3,\quad [z'],\quad +1,\quad +2,\quad [z],
           \quad -3,\quad -1,\quad -2 .
\]
Move every continuation, branch and observation at the old loss
endpoint to the end of the block. Then $p,q$ are below the required
losses and $f$ stays outside the third gain. The row $z$ sees three
ones, $z'$ only the third. No block has an observation of another
block in its interior. Both signs of every variable are active
throughout each block, including on the side branches, as required
for $z'$. One can also place $z'$ after the first two losses by
using $+3,+1,+2,[z],-1,-2,[z'],-3$ instead.

\paragraph{Distributing the pins.}
The construction so far has $\kb=0$,
$k_P=p_P=2v+8c$ and $k_F=p_F=4c$. A single row such as $t$
can still carry many pins. For each old row $u$ of pin degree $d_u$
make a core $X_u$ consisting of one reference copy and a separate
copy for each incident pin. Add three private leaves $a,b,c$ to
give $Y_u=X_u\cup\{a,b,c\}$. Replace each old support by the union
of its blocks $Y_u$ and place each pin on its own core copy.
Use three guard columns per block, with supports
\[
               X_u\cup\{a\},\quad X_u\cup\{b\},\quad X_u\cup\{c\}.
\]
Each has a single pre-gain pin on its own fresh dummy row.
Every other dummy cell is a free zero.

\begin{lemma}[Core guard]\label{lem:guard}
No clade containing a row outside $Y_u$ can meet $X_u$ partially.
\end{lemma}

\begin{proof}
Such a clade $D$ would cross all three guard supports.
By~\eqref{eq:cladeforce} the three gains all contain $D\cup X_u$
and each adds its own leaf. Two missing leaves would give intersecting
incomparable gains. Two present leaves would give losses that both
contain the exterior row, each containing just the other of those two
leaves. Thus at most one leaf is missing and at most one present,
impossible with three.
\end{proof}

To lift a certificate replace each set by its union of blocks,
leave the dummies at the root and take the guard pairs, in order,
\[
 (Y_u,\{b,c\}),\qquad (X_u\cup\{b,c\},\{c\}),\qquad
 (X_u\cup\{b,c\},\{b\}).
\]
Their differences give the supports. They are mutually laminar,
miss every dummy and coexist with every lifted set. Conversely
an old gain in a column pinning $u$ contains a support row outside
$Y_u$ because the support was nonempty. All of $Y_u$ misses this
support. By Lemma~\ref{lem:guard} the pin therefore transfers to
the reference copy, for either pin type. Restricting to all reference
copies recovers an old certificate.

Since $\sum_u d_u=m_0$, the final dimensions are
\[
              n'=7n_0+m_0,\qquad m'=m_0+3n_0.
\]
All supports remain nonempty. Now
$k_P=p_P=r_P=2v+8c$ and $k_F=p_F=r_F=4c+3n_0$.
The two pinned row sets are disjoint, $\kb=0$ and $\drow=1$.
In contrast, the variable columns and the reference copies of the
private rows alone give a $K_{2v,12c}$ in the support graph.

\subsection{Exactly one pin of each type}

Return to the base matrix. Split a column $(S,P,F)$ with $S,P$
nonempty into the columns $(S,\{p\},F)$ for $p\in P$. A certificate
for the unsplit column supplies the same pair for each copy. In
reverse the copy gains $A_p$ intersect on $S$ and hence form a
chain. Keep a largest gain $A^*$ and its loss $B^*$. For every
$p\in P$,
\[
                  p\in B_p\subseteq A_p\subseteq A^*=S\cup B^* .
\]
Disjointness from $S$ gives $P\subseteq B^*$, and $A^*$ already
excludes $F$. Selecting one such pair per column only deletes sets
from the laminar family.

The support hypothesis matters. On three rows prescribe clade $13$
and take $(S,P,F)=(\varnothing,12,3)$. The only pair $(12,12)$
crosses $13$, whereas the two copies admit $(1,1)$ and $(2,2)$
together. The prescription can itself be enforced by a column
$(13,\varnothing,2)$.

Now add a single row $r_0$. Pin it pre-gain in the $2v$ variable
columns and leave it a free zero elsewhere. All other entries are
unchanged. Place $r_0$ at the all-zero root in the forward direction.
In reverse forget that row before selecting the largest gains.
Each clause and position column has split in two, and each variable
column has stayed single. This gives dimensions
$(2+2v+8c)\times(2v+8c)$ with $S_i\ne\varnothing$ and
$|F_i|=|P_i|=1$ throughout.

\subsection{Fixed slices and exponential lower bounds}\label{sec:slices}

To realize exactly $\kb=q_0>0$ append $q_0$ disjoint triples of
fresh rows with one new column $(x,y,z)$ per triple, using only
free zeros elsewhere. Use $(A,B)=(xy,y)$ beside the old tree.
This adds $3q_0$ rows and $q_0$ columns and retains the row bound
one. Here $q_0$ counts mixed columns, independently of prescriptions.

For an exact maximum pin degree $d\ge1$ append one shared row
and $d$ distinct support rows. Give each of $d$ new columns one
of these singleton supports and a pin of the chosen type on the
shared row. For pre-gain pins use singleton gains. For post-loss
pins use a branch with a gain, placement and loss for each support
in succession, and put the shared row at its end. This adds $d+1$
rows and $d$ columns without introducing a mixed column. Disjoint
copies also give separate prescribed positive maxima for the two
types. Restriction reverses both paddings. By Lemma~\ref{lem:certificate}
these fixed slices are $\NP$-complete. Thus parameterization by $\kb$ is
para-$\NP$-complete and admits
no XP algorithm unless $\PT=\NP$.

\begin{proof}[Hardness and ETH bounds in Theorems~\ref{thm:directed}
and~\ref{thm:atlas}]
Both promises give equivalences with the base construction and hence
with satisfiability. All displayed matrices take $O((v+c)^2)$ time
and space to write densely, with $n+m=O(v+c)$, also after fixed
padding. Under ETH take a positive lower exponent for \sat{} on
$v$ variables. Apply the Sparsification Lemma~\cite{ipz} with an
exponent $\varepsilon$ smaller than half this value. It gives a disjunction of
at most $2^{\varepsilon v}$ formulas, each with $c=O_\varepsilon(v)$,
in time $2^{\varepsilon v}(v+c)^{O(1)}$. Repeating literals
and adding a tautology preserve linear size. A solver taking
$2^{o(n)}$, $2^{o(m)}$ or $2^{o(n+m)}$ times a polynomial would
use less than the remaining exponent, a contradiction.

The same argument applies to each parameter in
Theorem~\ref{thm:atlas}. In these constructions there are at most
two pins per column, so each parameter is $O(v+c)$. For treewidth
take one bipartition class in every bag and add one opposite
vertex at a time. No lower bound on the parameter in terms of $v$
is needed.
\end{proof}

\section{Mixed constraints through maximal supports}\label{sec:atlas}

We prove the upper bounds of Theorem~\ref{thm:atlas}. There are two
ways to control the choices left by mixed pins. A bound on the
number of exceptional columns lets us compare their event clades
before building the hierarchy. A bound on the support incidence
graph instead limits the subproblems left by fixing a largest gain.
Both arguments need an exact description of those subproblems.
With no rows or no columns use the root alone. With one row,
serialize the prescribed gains and losses on one path as in
Section~\ref{sec:compact}.

\subsection{Factors of a closed hierarchy}\label{sec:factors}

Recall $T_i=S_i\cup P_i$. Columns with $T_i=\varnothing$ may use
two empty sets. In a fixed witnessing hierarchy the \emph{canonical}
pair for any other column is
\[
                 A_i=L(T_i),\qquad B_i=A_i\setminus S_i .
\]
Indeed intersect both sets of any available pair with $L(T_i)$.
The intersection of two clades in the hierarchy is empty or a clade,
and the new pair preserves all pins. These choices can be made
simultaneously. Adjoin singletons and the top as usual.

Apply closure by~\eqref{eq:cladeforce} and~\eqref{eq:pin}, now
retaining empty supports and applying the strict-containment test
only to \emph{nonempty} supports. These rules are necessary for mixed
pins. For a forced column keep its pair. For each remaining nonempty
$T_i$ let $H$ be its least container in the closed hierarchy.
Use $(H,\varnothing)$ if $S_i=H$ and $(H,H)$ if $S_i=\varnothing$
and $H$ misses $F_i$. Otherwise $H$ is internal and $T_i$ meets
at least two children. A child meeting $S_i$ cannot cross it, and
one strictly containing a nonempty $S_i$ would also contain $P_i$.
Thus $S_i$ is a union of children.

\begin{lemma}[Exact factorization]\label{lem:factor}
At each $H$ form a \emph{factor} on its children, using its remaining
columns. Project each support to its constituent children and each pin
to the child containing it, ignoring pre-gain pins outside $H$.
A certificate extending the hierarchy exists exactly when no child
receives conflicting requirements in a column and all factors are
feasible.
\end{lemma}

\begin{proof}
In a witnessing refinement the canonical gain lies inside $H$ and
meets two or more children, so is a union of whole children.
Its difference with the support is also such a union. This proves
necessity, including for empty supports. Conversely replace each
quotient row by its entire child. Every expanded gain avoids the
outside pre-gain pins. Sets from a descendant lie inside a single
child at an ancestor. The expansions therefore coexist with one
another, the closed hierarchy and the recorded pairs.
\end{proof}

At a binary endpoint a surviving $T_i$ meets both children and
$S_i$ is empty or one child. A collision-free projection leaves no
pre-gain pin there. Thus $(H,H\setminus S_i)$ works. This is an
exact acceptance test.

We use this factorization in two ways. A small number of exceptional
columns permits guessing an inclusion forest of their events. The
resulting order supplies the missing constraints on a projected
block of rows (Appendix~\ref{app:orders}). We now develop a different
approach that works even if every column bears both types of pins.

\subsection{A dynamic program on row subsets}\label{sec:rowdp}

For every nonempty $W\subseteq U$ store whether it has a binary
hierarchy passing the following local split tests with the
\emph{original} columns. Accept singletons. For larger $W$ try
$W=X\dot\cup Y$ with both children nonempty and accepted.
\begin{enumerate}
\item If $T_i\subseteq W$ meets both children, require $F_i\cap W=\varnothing$.
If also $S_i\ne\varnothing$, at most one child may meet $W\setminus S_i$.
\item If $W$ crosses $S_i$, at most one child may meet $W\setminus S_i$.
\end{enumerate}
Store one passing split if any. The first test is necessary at the
canonical gain. The second is necessary at a crossing by
\eqref{eq:cladeforce}. In either case a nonempty proper loss must
lie in a single child.

For sufficiency read the hierarchy at $U$. At $A=L(T_i)$ for
nonsingleton $T_i$ the first test holds. When $S_i\ne\varnothing$,
follow the nonempty difference $A\setminus S_i$ into its unique
containing child until it is a whole node. Every mixed node after
the first descent crosses $S_i$, since the discarded sibling at
the first step consisted of support rows. Hence the second test
continues this descent. This finds exactly the loss clade.
Empty supports use both events on $A$ and requirements of size
at most one are immediate. Thus the canonical pairs work.

There are at most $3^n$ ordered splits in all, assigning each row to
a child or to the outside. Time $O(3^nN^3)$ suffices with explicit
vectors. A directly indexed exponential table takes $O(2^nN^2)$
words with addresses long enough for it. Equivalently, to keep
individual arithmetic words logarithmic, one can use sequential
storage. At each cardinality generate the splits as records, sort
and join them first by one child and then by the other against
the sorted table of smaller sets, and group surviving records by
parent. Binary radix passes on explicit $n$-bit keys take $O(n^2)$
word transfers per record including copies. Scanning the old
table at every size and tracing choices by repeated scans fit the
same time bound. This form needs no unit-cost arithmetic on an
exponential address. Polynomial-space algorithms below use ordinary
$O(\log N)$-bit indices.

\subsection{Connected pieces and maximal supports}\label{sec:pieces}

\paragraph{Simplification.}
On a row set $W$ restrict pins to $W$. Remove a column with
$P=\varnothing$ and either $|S|\le1$ or $S=W$ using
$(S,\varnothing)$. For $S=\varnothing$ and $|P|\le1$ use $(P,P)$.
For an empty support without local pre-gain pins use $(W,W)$.
All such choices coexist with every hierarchy on $W$.
Split into components of the remaining hyperedges $T_i$, including
isolated rows. Recurse on proper components, assigning each remaining
column to the component of $T_i$. Restriction proves necessity,
and disjoint union proves sufficiency since outside pre-gain pins
are respected.

In a connected remainder some pending gain must equal $W$.
Indeed the maximal distinct gains are disjoint and every $T_i$
lies inside one, so connectivity gives a unique maximal gain.
It has nonempty support, since every remaining empty support has
a local pre-gain pin. Consequently for $s=0$ it suffices to simplify
and split, rejecting any nontrivial connected remainder. Direct
scans at the at most $2n-1$ component nodes take $O(N^5)$ time and
$O(N^3)$ words even with copies on the stack. With one pin of
each type per column all empty supports use singleton pairs.

\paragraph{Empty supports and rooted triples.}
Represent the rows as leaves by adding event-free pendant edges
if necessary. A rooted triple $xy\mid z$ means that a clade contains
$x,y$ and excludes $z$. Suppose every support is empty. Column $i$
then asks for a single set $A_i=B_i$ containing $P_i$ and avoiding
$F_i$. The empty set is allowed if $P_i$ is empty.
Equivalently impose all triples
\[
             xy\mid z\qquad(x,y\in P_i,\ x\ne y,\ z\in F_i).
\]
The forward implication uses the same clade for every triple.
Conversely, for $|P_i|\ge2$ take the least clade containing $P_i$.
Two of its children contain rows $x,y$ of $P_i$. Every clade
containing both contains this least clade, so the triples exclude
every member of $F_i$ from it. A singleton or the empty set deals
with the other two cases. The chosen sets all belong to the same
hierarchy, up to the formal empty set. Conversely a prescribed
triple is one column with $P_i=\{x,y\}$ and $F_i=\{z\}$.

The simplification and splitting procedure is therefore a compressed
form of the rooted-triple consistency algorithm BUILD~\cite{aho-build}. On a current
row set, a nonvacuous column connects all pairs in its remaining
post-loss set whenever at least one excluded leaf remains. Using a
single hyperedge gives exactly the same components, without forming
the triples. For nonempty supports the choice of a spanning gain also matters.

\paragraph{Candidates for a spanning gain.}
Try the distinct inclusion-maximal remaining nonempty supports.
By Lemma~\ref{lem:nested} some such support has a spanning gain
in any solution. For a given support any one copy with no local
pre-gain pin can serve if some copy spans. Substitute the spanning
pair for that copy, since all its post-loss pins lie outside the
support. Skip a support with no eligible copy. If two maximal
supports intersect and cover $W$, try just those two. Their gains
meet and the larger contains $W$.

For a trial of $S_i$, commit one eligible copy with pair
$(W,D)$, $D=W\setminus S_i$, and close with this loss prescribed.
Reject any failure. Also test feasibility of the unpinned supports
with the resulting hierarchy prescribed, by
Section~\ref{sec:directed}. This extra polynomial test will control
the number of trials that lead to recursion. A feasible choice
passes both tests. Keep the committed and forced pairs and factor
the remaining columns by Lemma~\ref{lem:factor}.

\begin{lemma}[The remainder and the size of the factors]\label{lem:pay}
Let $C$ be the union of the intersection component of $S_i$ among
the pending nonempty supports, ignoring pins. Write $V=W\setminus C$.
If nonempty, $V$ is a clade of the closure with no new nontrivial
proper subclade inside it. At any factor node $H$ not contained
in $V$, some column absent from the factor supports every child
of $H$ in full, with at most one exception.
\end{lemma}

\begin{proof}
Start at $D_0=W,D_1=D$. While a support $S_j$ crosses $D_a$,
follow the forced loss
\[
                     D_{a+1}=D_a\setminus S_j .
\]
Each decrease is strict and leaves a nonempty set. Every removed
row belongs to $C$ since a crossing support meets already removed
rows. If $V\ne\varnothing$, any support connecting removed rows
to remaining rows of $C$ would cross the current set, since it
misses $V$. The chain therefore ends at $V$. Every nontrivial
clade generated by closure contains or misses $V$ in full. Indeed
this holds for $D$, and a support inside $V$ cannot cross such a
clade. A crossing support in $C$ gives two clades with the same
property. Singletons force nothing.

For a node $H$ with $H\subseteq D_a$ and $H\not\subseteq D_{a+1}$,
laminarity makes $H$ disjoint from $D_{a+1}$ or a strict container
of it. In the latter case at most one child contains that clade,
possibly as an equal set. All other children lie in the support
responsible for the step, including the initial step. Its column
is committed or forced. If $V=\varnothing$ and $H$ lies inside
the terminal set, connectivity supplies a support meeting removed
and remaining rows. It contains that entire terminal set since
there is no crossing left. Its column is resolved or assigned
strictly higher and covers all children.
\end{proof}

Call factors not contained in $V$ the \emph{outside factors}.
Solve all of them before accepting a choice. If one fails, try the
next candidate. Once all pass, commit to the choice and solve
the remaining columns with $T_j\subseteq V$ on $V$ just once,
keeping already resolved pairs. Failure of this last call rejects
the whole problem. Indeed any original solution restricts to a
solution of those columns on $V$. Conversely, the trial attaches
around any such solution by Lemmas~\ref{lem:factor} and~\ref{lem:pay}.
When $V$ is empty there is no such call. If all trials fail, reject.
Proper components and remainders lose rows. Outside factors lose
at least the committed column. This proves termination and
correctness by induction. Expand quotient sets on return.

\paragraph{Bounded support size.}
By Lemma~\ref{lem:pay} each outside factor has at most $s+1$ rows.
Solve it directly by Section~\ref{sec:rowdp}. The ordinary component
and remainder calls form a tree of $O(n)$ nodes, charging a unary
remainder edge to a removed row. At most $m$ trials per node and
$2n$ factors per trial suffice. Closure and factorization by repeated
vector scans take $O(N^4)$ per trial, using the hierarchy size bound
and at most $2m$ forced attempts. The unpinned test with $O(n)$
prescriptions also fits this bound. Including reconstruction gives
the conservative time bound $O(3^{s+1}N^{11})$. This covers empty
supports, upper bounds on support size and exact sizes alike.

\subsection{Counting the trials that lead to recursion}\label{sec:endpoints}

A trial is charged if it passes
closure and the unpinned feasibility test. We may count all trials
that would pass, even when the search stops early. Consider distinct
inclusion-maximal nonempty proper supports on $W$, with adjacency
given by intersection. Their components have the same unions as
those of all nonempty supports, since every support lies in a
maximal one. To count charges we may discard all pins and
even the columns outside the family being considered.

\begin{lemma}[Private rows and endpoints]\label{lem:endpoints}
Let $\mathcal C$ be a connected antichain of nonempty proper subsets
of $W$ in which no two intersecting members cover $W$. Say that $S\in\mathcal C$
\emph{passes} if the unpinned family $\mathcal C$ has a witness displaying $W\setminus S$ as a clade. At most three
members pass this test, and at most two do if $\bigcup\mathcal C\ne W$.
\end{lemma}
\begin{proof}
We may assume that some member passes and that the family has
at least two members. Fix any passing $S$ and prescribe $D=W\setminus S$.
For any neighbor $T\in\mathcal C$, the sets $D,T$ cross. The three
nonempty parts are $T\setminus S$, $W\setminus(S\cup T)$, and
$S\cap T$. By~\eqref{eq:cladeforce} the gain of $T$ is $D\cup T$. These gains all
contain the same nonempty $D$, so they are nested. Intersecting with
$S$ shows that the nonempty traces $S\cap T$ form a chain. Each
trace is proper by incomparability. A row of $S$ outside the largest
trace belongs to no other member of $\mathcal C$. Moreover all
neighbors of $S$ meet each other. Thus deleting $S$ leaves a
connected family if any members remain.

Suppose first that $z\notin\bigcup\mathcal C$ for some $z\in W$.
In the witness for $S$ we may give it the pair $(W,D)$, since both
clades are present. Project each row to the last common vertex of
its path and the root path to $z$. The gain and loss of $S$ both lie
on the latter path, so $S$ is an interval of projections.
Every neighbor has observations both inside and outside this interval. A gain off the path would project its entire support to one
point, which cannot give both kinds of rows. Thus the neighbor's
gain lies on the path, and so does its loss because $z$ misses its
support. Connectivity gives interval representations for the
whole family.

Rows with the same projection have identical membership in these
supports. Order the intervals by their first occupied positions. Their last
occupied positions have the same strict order, by the antichain
property. Consecutive intervals meet by connectivity. The two neighbors of an
interior interval have incomparable traces on it.
The preceding neighbor covers its first observed position but
not its last, and the following neighbor covers its last but not
its first.
The chain condition proved above excludes that interior member
from passing, even in a different witness. This proves the
two-endpoint bound.

Finally, if the family covers $W$, delete any passing $S$.
The remaining connected family misses its private row and therefore
has at most two passing members. A witness for any other passing
member still works after deleting $S$, since the ground set and
the prescribed complement are unchanged.
\end{proof}

Every charged support passes the test in its component by restriction.
Three is sharp even for the original filters. Take $W=\{x,a,b,c\}$ and the three
unpinned supports $\{x,a\},\{x,b\},\{x,c\}$. For the first, use
gain $W$ and loss $\{b,c\}$. Give both other columns gain
$\{x,b,c\}$ and respective losses $\{c\},\{b\}$. Permuting
$a,b,c$ shows that each of the three choices passes.
If an intersecting pair covers $W$, the shortcut of Section~\ref{sec:pieces}
already calls for at most two trials.

\paragraph{Consequences of the trial bound.}
The number three is useful because a trial in a covering component
with no two-support shortcut removes at least two columns. One is
committed and a neighbor is forced. This pays for all three branches
with weight $(|W|-1)2^m$ when $m$ columns remain. In a noncovering
component at most two choices reach recursion. Only the first
successful outside solution leads to a remainder call. Appendix~\ref{app:bounds} makes
this accounting precise. For incidence bounds the same trial count
must hold across a sequence of changing complements. Sharing each
outside computation over that sequence gives a constant factor per
level until a small row set remains.

\begin{table}[!ht]
\centering
\caption{Mixed constraints without prescriptions. Each parameter in a list
is taken separately. The biclique condition concerns the support graph.}
\label{tab:atlas}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Parameter or restriction & Result & Section\\
\midrule
$\kb$ & $\NP$-complete at each fixed value, including zero & \ref{sec:slices}\\
Max.\ pins per row, total or by type & $\PT$ at zero, $\NP$-complete at each positive value & \ref{sec:slices}\\
$k\in\{k_P,k_F,p_P,p_F\}$ & $2^{O(k\log(k+2))}N^{O(1)}$ & \ref{sec:forest}\\
$r_P,r_F$ & $\PT$ at zero and one, open here from two on & \ref{sec:postorder}--\ref{sec:preorder}\\
$s=0$ & $\PT$, always yes for $|F_i|=|P_i|=1$ throughout & \ref{sec:pieces}\\
Maximum support size $s$ & $O(3^{s+1}N^{11})$ & \ref{sec:pieces}\\
No $K_{b,b}$, $b\ge1$ & $O(99^bN^{15})$ & \ref{sec:biclique}\\
Max.\ ones or nonfree cells per row $d$ & Same bound with $b=d+1$ & \ref{sec:biclique}\\
Incidence treewidth $w$, either graph & $2^{O(w)}N^{O(1)}$ & \ref{sec:biclique}\\
Rows $n$ & $O(3^n N^3)$ & \ref{sec:rowdp}\\
Columns $m$ & $O(2^m N^{12})$ in $O(N^5)$ space & \ref{sec:columns}\\
\bottomrule
\end{tabular*}
\end{table}

\FloatBarrier

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, and manuscript drafting.

\clearpage
\appendix
\section{Matching zero triples given by indices}\label{app:sparse}

By Proposition~\ref{prop:triples} a matching must hit \emph{every} triple.
We can use
that threshold twice, first to propagate a single local choice and
then to decide how different local choices can share rows.

\paragraph{Propagation.}
Deduplicate the triples. Join triples sharing two rows and consider one connected
component with $f$ triples on $v$ rows. Keep only pairs actually selected to hit a
triple. Each triple has a unique selected pair in any covering matching. If
$abc,abd$ share $ab$, the three possibilities on $abc$ force, respectively,
\[
 ab\mapsto ab,\qquad ac\mapsto bd,\qquad bc\mapsto ad.
\]
Indeed in the latter two cases the used vertex of $ab$ cannot be reused in a
different pair. Thus a choice at one triple determines choices throughout a spanning
tree of the component. Try its three possibilities. In each traversal check a mate
array for consistent assignments, allowing identical pairs. Inconsistency rejects
this possibility. Conversely if all selected pairs are consistent they form a
matching covering every triple, so there is no need to test redundant propagation
edges separately. A component with no possibility rejects.

Call a row free for a possibility if none of its local selected pairs uses it.
Distinct components cannot share a selected pair, since triples containing that pair
would then be adjacent. Consequently their only interaction is that at most one
component may consume a given row.

\begin{lemma}[Free rows]\label{lem:free}
A component can be fixed to one possibility without loss, or each of its
possibilities leaves at most one free row.
\end{lemma}

\begin{proof}
If three distinct triples contain the same pair $ab$, that pair is mandatory.
Without it each of the three different third rows must match to $a$ or $b$,
impossible. Propagation now gives at most one possibility. Assume every pair occurs
at most twice. Visiting the component in connected order shows $v\le f+2$, as every
further triple introduces at most one row. Every possibility needs at least $\lceil
f/2\rceil$ pairs, using twice as many rows. Two free rows require equality $v=f+2$,
even $f$, and exactly $f/2$ selected pairs, each hitting two triples.

In this equality case, every new triple in connected order introduces a fresh row
and has just one older neighbor. Its only old pair can occur in just one earlier
triple. Hence the adjacency graph of triples is a tree. A possibility with two free
rows induces a perfect matching of that tree, pairing triples hit by the same
selected pair. A tree has at most one perfect matching since the symmetric
difference of two distinct ones contains a cycle. Each adjacency determines its
shared pair, so at most one possibility leaves two rows free. Every other
possibility uses all $v$ rows by parity. Switching to the two-free possibility can
only release resources for other components. Fix it whenever it exists.
\end{proof}

\paragraph{Assigning shared rows.}
For a fixed possibility, mark its used rows consumed and ignore its free rows. For
any other component, mark as consumed each row it uses in every possibility. Two
compulsory consumptions of one row reject. For each remaining incidence of a
component and a row that it can free, put one undirected edge between these two
vertices in a bipartite graph. A row with compulsory consumption is blocked, meaning
it has no spare capacity. Every other vertex has capacity one.

Orient an edge toward the component if it must free that row, and toward the row if
the component may use it. A covering matching gives an orientation satisfying every
indegree capacity, by Lemma~\ref{lem:free}. Conversely at a component with an
incoming edge choose a possibility freeing the specified row. At a component with
none choose any possibility. A component may free an additional unneeded row when no
incoming edge was assigned to it. This does no harm. Row capacities and the
compulsory marks guarantee disjointness of the local matchings.

A connected graph on $v'$ vertices with $e'$ edges and $b$ blocked vertices admits
this orientation exactly when $e'+b\le v'$. Necessity is summation of capacities.
For sufficiency take a spanning tree. If there is a blocked vertex, there is just
one and the graph is a tree. Orient away from it. With none blocked, a tree can use
any root. In the remaining case there is just one extra edge. Direct it toward one
endpoint and orient the spanning tree away from that endpoint. These are all the
cases.

\paragraph{Implementation and tree.}
Sort the three indices within each triple and deduplicate by stable
counting passes. Sort the three pair incidences per remaining triple
by the two endpoints. Within each group join the first triple to all
the others.
This star preserves connectivity even for a pair of high codegree and avoids listing
the edges of a clique. Store a choice by the omitted row. Across a shared pair the
omitted endpoints exchange, and an omitted third row maps to the other third row.
Keep a list of touched rows per component and restore just their mate entries. If a
unique possibility leaves just one free row, allowing it in the optional graph is
valid by the same orientation proof. Spanning-tree parent pointers are reversed only
on the path to the chosen root.

There are five stable counting passes on keys from $0$ through $n-1$, three on
triples and two on pairs. There are at most $3m$ pair records and $6m$ directed
adjacency records. Over components there are at most $3m$ touched row occurrences
and three traversals per component. The assignment graph has at most $n+m$ vertices
and $3m$ edges. These bounds account for both time and space, including duplicates,
isolated rows and extraction of a matching.

Use a star with a stem for each selected pair and attach its two leaves there. On
four rows two complementary pairs share one internal edge. On three rows keep the
original star. For each original triple use a constant number of mate tests to
identify the pair and the remaining row. Put its changes on the stem and the
remaining pendant, with the first row bit determined by membership in the triple.
Uniform triples on three rows have no changes. Use the same linear contraction as in
the dense algorithm. This gives the compact tree in $O(n+m)$ time and words without
expanding the matrix.

\begin{proposition}[Mandatory partners]\label{prop:partners}
In a feasible family of triples, if a row $x$ is matched in every covering matching,
it has at most three possible partners over \emph{all} covering matchings. Three is
attained on the four triples of a four-element set.
\end{proposition}

\begin{proof}
An edge incident with mandatory $x$ must occur in at least one triple, since
otherwise that edge could simply be deleted. Work with the components of triples
sharing pairs. If any component uses $x$ in every local possibility, all possible
partners come from its at most three possibilities. This includes the case of a
fixed component that uses $x$. Indeed a unique possibility is compulsory, and when
Lemma~\ref{lem:free} fixes the two-free possibility every alternative uses all rows
of the component.

Suppose no component uses $x$ compulsorily. Normalizing the possibilities as in
Lemma~\ref{lem:free} cannot remove a possible partner of $x$. Switching an option
that uses $x$ to a dominating one that frees it would yield a global covering
matching leaving $x$ unmatched, a contradiction. Switching other components cannot
change its partner. Hence the optional incidence graph still realizes every possible
partner of $x$, and $x$ is unblocked.

In the connected component of this graph containing $x$ one must have $e'+b=v'$.
Otherwise it is an unblocked tree and orienting it away from $x$ forces every
incident component to free $x$. At equality every capacity is tight. A tree with one
blocked vertex has a unique orientation, forced away from that vertex. An unblocked
connected graph with one cycle has at most two orientations. Removing leaves forces
their incident edges toward them, leaving the choice of the direction of the cycle.
In either case every component vertex receives one edge. The row on that edge is to
be free, and this determines the local possibility uniquely. Indeed in any triple
containing that row the other two must be paired, which propagates to the entire
local component. Thus at most two partners occur in this case. On four rows the
three perfect matchings all cover all four triples, and a single pair does not.
\end{proof}

Consequently no construction with any number of auxiliary rows can encode general
size-$k$ matching under the following natural pair-preservation conditions. Every
cover must contain a size-$k$ matching of the input graph on its designated original
rows, and every input size-$k$ matching must extend to some cover retaining its
pairs. For $k\ge1$ take a four-leaf star and $k-1$ isolated edges disjoint from the
star and each other. Every such matching needs the center, and all four center
partners are possible. This contradicts Proposition~\ref{prop:partners}. The
conclusion concerns this preservation of original pairs.
It leaves indirect encodings open. This completes the proof of
Theorem~\ref{thm:unrooted}.

\section{Minimal obstructions and non-finiteness}\label{sec:examples}

There are no prescriptions in this section. Forgetting rows or columns
preserves feasibility, as does enlarging a pinned domain to $\{0,2\}$.
Thus single deletions and single pin relaxations suffice to test
strict minimality.

\subsection{The role of the root}

\paragraph{The star criterion.}
On a star with one leaf per row, a column with center state one has a
separate zero component for each zero leaf. With center state zero it
has a separate one component for each one leaf. Thus a star works
exactly when
\[
          |Z_i|\leq 2\quad\text{or}\quad |S_i|\leq 1
          \qquad\text{for every }i.
\]
Use center state one in the first case and zero in the second, choosing
either when both apply. These are exactly the columns that need only
formal and pendant splits.

\paragraph{Four rows separate the root conventions.}
Consider the known rooted four-row obstruction with supports
$12,13,24,34$~\cite[Eq.~(19)]{dolphyin} (credited there to S.~Xie).
Its supports are the edges of a four-cycle. In the unrooted
model the star with center $1111$ realizes all four columns.
Now require an all-zero root. In each column there is a unique entrance
to its one region and at most one exit, since the root already lies in
one zero component. The descendant row sets of the corresponding gains
and losses are laminar, and subtracting the loss from the gain gives
the support.

The maximal distinct gains cover the rows. Each support lies in one
such gain, and the four support pairs form a connected graph on the
rows. Thus there is only one maximal gain set, $1234$. By symmetry
take it to be the gain for $12$, whose loss is then $34$. The gain
for $13$ meets $34$ and contains $1$, so contains $134$. It cannot
also contain $2$, since its loss would then be $24$, crossing $34$.
It equals $134$. The same argument gives $234$ for the gain of $24$.
These gains intersect without either containing the other, a
contradiction. Adding an observed all-zero row to the unrooted matrix
also destroys feasibility, since one could root at its placement
and then forget this extra observation.

\paragraph{Longer cycles.}
Let $C_s$ also denote the vertex--edge incidence matrix of the simple
cycle of length $s$, with vertices as rows. These are the cycle
matrices in Tucker's characterization of the consecutive-ones
property~\cite{tucker}. Failure of an interval ordering rules out a
single branch. To rule out all trees we use the split at two sibling
leaves.

\begin{proposition}[Minimal forbidden cycles]\label{prop:cycles}
For every $s\geq5$, $C_s$ is infeasible for unrooted binary
$(1,2)$-phylogeny and for both one-sided directed problems with
all pins empty. Every proper submatrix is feasible in all three
problems.
\end{proposition}

\begin{proof}
Suppose an unrooted witness exists. By Lemma~\ref{lem:criterion}
and the binary refinement in Section~\ref{sec:extension}, a binary
leaf tree displays the required sides. Take a cherry, a pair $u,v$
of leaves with a common neighbor, for example the two children of a
deepest internal node in the oriented hierarchy. Its split is
$[\{u,v\}]$.

At least two distinct vertices $x,y$ outside the pair are adjacent
in the cycle to a member of the pair. For adjacent $u,v$ take their
other neighbors. For nonadjacent $u,v$ take the two neighbors of $u$.
An edge from the pair to $x$ gives a column with one support row on
each side of the cherry split and a zero on each side. By
Lemma~\ref{lem:force} the outside zero part is
$U\setminus\{u,v,x\}$, forcing $[\{u,v,x\}]$. Likewise
$[\{u,v,y\}]$ is forced. Their four intersections contain $u$, $x$,
$y$ and a vertex outside $\{u,v,x,y\}$, respectively. This contradicts
compatibility. A directed witness would give an unrooted one by
identifying states 0 and 2 and forgetting the root.

Deleting a column leaves a path. Deleting a row leaves a path and
two singleton supports. In path order each support is an interval.
On a rooted path gain each character just before its interval and
lose it just after, serializing events between observations. This
also gives an unrooted witness. Further row or column deletions
preserve feasibility by forgetting observations or coordinates.
\end{proof}

\subsection{The two directed minima}\label{sec:smallpins}

The minimum in each language is $(3,2)$. On at most two rows every subset belongs to
the same laminar hierarchy, so even the whole family of possible columns fits. One
column on any number of rows is feasible by~\eqref{eq:certificate}.

On three rows choose distinct names $a,b,c$. A binary refinement has exactly one
size-two clade. Each column can be evaluated separately on the three possible
choices.

\paragraph{Pre-gain.}
Only a two-element support with the third row pinned pre-gain restricts the choice.
It forces exactly its own pair. A two-element support with a free third row can use
the top and a singleton loss. Singleton and full supports need no other clade.
Consequently the only minimal pair of columns up to symmetry consists of $ab$ with
$c$ pinned and $ac$ with $b$ pinned. Relax either pin and use the remaining forced
pair. Choosing the common support row gives three unordered column sets on labeled
rows.

\paragraph{Post-loss.}
Only singleton supports restrict the choice. For support $a$, the pair $ab$ is
forbidden exactly when $c$ is pinned, by~\eqref{eq:pin}. Otherwise with this pair
take gain $ab$ and loss $b$ if needed. The same applies to $ac$ with $b$ in place of
$c$. The pair $bc$ always works by taking the top and loss $bc$. A two-element
support can always take the top and a singleton loss. Thus two columns must forbid
all three pairs, with each pin forbidding exactly one pair. Strict minimality
requires no overlap among the forbidden pairs. One column must have both pins and
the other just one. Up to symmetry the answer is
  \[
             (S_1,P_1)=(a,bc),\qquad (S_2,P_2)=(b,a).
  \]
The first forbids $ab,ac$ and the second forbids $bc$. Relaxing any pin frees its
corresponding pair, giving the witness by the preceding rule. There are $3\cdot2=6$
such unordered sets on labeled rows, by choosing the doubly pinned support and then
the other support.

Row and column deletions work by the lower-dimensional observations. The necessity
of considering a binary refinement follows by adding distinct singleton leaves and
grouping children while preserving all event clades.

\subsection{Two strictly minimal families with pins}

\paragraph{Pre-gain pins on a path.}
For every $k\ge3$ take rows $1,\ldots,k$ and $k-1$ supports $S_j=\{j,j+1\}$. Pin $k$
pre-gain in the first column and $1$ pre-gain in the last. All other zeros are free.

In a feasible certificate some gain must be the whole set. Indeed the maximal
distinct gains are disjoint, cover the rows, and each path edge is contained in one
of them. Connectivity gives one maximal member. The endpoint edges cannot have such
a gain because of their pins. For an interior edge $\{j,j+1\}$ the corresponding
loss would be
\[
                      B=U\setminus\{j,j+1\}.
\]
Both neighboring supports cross $B$ since $k\ge4$ in this case.
Rule~\eqref{eq:cladeforce} forces gains $B\cup\{j\}$ and $B\cup\{j+1\}$, which cross
each other. For $k=3$ there was no interior edge. This proves infeasibility.

Here and below a path of rows $u_1,\ldots,u_t$ with consecutive pair supports can be
realized by suffixes. For the support $u_j u_{j+1}$ use the gain
$\{u_j,\ldots,u_t\}$ and the loss $\{u_{j+2},\ldots,u_t\}$, empty if necessary. Use
disjoint families for different paths.

\begin{enumerate}
\item Delete a column. The two path pieces separate the endpoints. Every surviving
pin is external to the path carrying its support. Use suffixes in increasing order
separately in each piece.
\item Delete a row. Use the same construction on the surviving path pieces. An edge
reduced to a singleton uses that singleton as its gain and no loss. Such a clade is
compatible with all suffixes and respects any remaining pin. A surviving full
endpoint edge either has lost its pin or lies in a different piece from the pinned
row.
\item Relax the first pin. Use the entire path in increasing order. The last gain
excludes row 1. Relax the last pin instead and use decreasing order.
\end{enumerate}

\paragraph{Post-loss pins on a cycle.}
For every $k\ge3$ use rows modulo $k$, with $S_i=\{i\}$ and $P_i=\{i+1\}$. The gains
cover the edges of a connected cycle, so one gain is the whole set. If it is the
gain of $i$, the loss is $U\setminus\{i\}$. It strictly contains the predecessor's
singleton support but misses its required pin $i$, violating~\eqref{eq:pin}.

\begin{enumerate}
\item Delete column $i$ or relax its pin. Order rows $i+1,i+2,\ldots,i$ cyclically
and stop at $i$. For each remaining singleton column use the suffix starting at its
own row as gain and the suffix just after it as loss. Every required successor is
later.
\item Delete row $i$. Use the same order omitting $i$. The predecessor's pin
disappears. The old column $i$ has empty support and a surviving post-loss pin, so
use the whole remaining set for both events. It is compatible with every suffix.
\end{enumerate}

\subsection{The two unrooted minima}

\paragraph{Five rows.}
Through four rows the star criterion settles every column.
On five rows the only obstructions to using the star are supports
of size two. Regard their distinct pairs as a graph $G$ on the
rows. By Proposition~\ref{prop:triples} the complementary triples
must all be hit by a matching. Extend a covering matching to two
pairs with unmatched row $a$. It hits the complement of an edge
exactly when the edge is incident with $a$ or is one of the pairs.
Thus feasibility is equivalent to $G-a$ being a matching for some
$a$, since this matching can be completed on the four remaining rows.

With at most three edges, remove a vertex of degree at least two if one exists. With
four edges any degree at least three also suffices. At maximum degree at most two
the four-edge possibilities on five vertices are a path on five, a triangle and a
disjoint edge, or a four-cycle and an isolated vertex ($C_4+K_1$). The first works
by removing the center and the second by removing a triangle vertex. The four-cycle
plus isolated vertex fails for every $a$. Thus this last graph describes exactly the
minimal $(5,4)$ examples. There are $5\cdot3=15$ unordered column sets on labeled
rows. Any row deletion is covered by the star and any column deletion by the
matching construction.

\paragraph{Three columns.}
For two coordinates all four row patterns fit on the path $00,01,11,10$. Fewer
columns are obtained by projection. Repetitions may share placements.

For three coordinates identify a pattern with $4x_1+2x_2+x_3$.
We claim that infeasibility is exactly containment of
\begin{equation}\label{eq:cube}
                    \{0,1,2,3,4,5,6\}.
\end{equation}
The all-one pattern $7$ is immaterial to the test.

First take the seven rows in~\eqref{eq:cube}. For each coordinate at most two edges
can change its bit. Indeed contracting its monochromatic components gives a tree on
at most three vertices. Contract every edge whose full label is unchanged. The
resulting tree has at most six edges, yet seven distinct row labels require at least
seven vertices. Equality holds everywhere. There are exactly those seven vertices,
each edge flips exactly one bit, and no label repeats. For a fixed bit its three
one-vertices comprise the weight-one vertex for that bit and two weight-two
vertices. The latter differ in two bits, so connectedness forces both edges from the
weight-one vertex to these weight-two vertices. Over the three coordinates these six
edges form a hexagon on the six nonzero vertices. A tree cannot contain that cycle.

Conversely, if any of the seven patterns is absent, a coordinate permutation makes
an absent pattern $0,1$ or $3$ according to its weight. Use the following tree on
all seven patterns other than that missing one. Unneeded patterns can remain
unobserved. Entries $ab$ are edges between labels $a,b$.

\begin{center}
\small
\begin{tabular}{@{}clccc@{}}
\toprule
Missing & Edges & \multicolumn{3}{c@{}}{Edges induced by ones}\\
\cmidrule(l){3-5}
 & & $x_1$ & $x_2$ & $x_3$\\
\midrule
$0$ & $13,26,37,45,57,67$ & $3$ & $3$ & $3$\\
$1$ & $02,26,37,45,57,67$ & $3$ & $3$ & $2$\\
$3$ & $01,15,26,46,57,67$ & $3$ & $2$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
In each row of the table the listed edges connect the seven vertices, each bit
changes twice, and its one-induced edges number one fewer than its one-vertices. A
subgraph of a tree is a forest, so those ones are connected. The two changes then
leave exactly two zero components. This proves the claim and gives every
row-deletion repair in~\eqref{eq:cube}. Column deletion uses the four-pattern path
above. There are $7!/3!=840$ labeled-row examples as unordered sets of three
columns, since the columns are distinct.

Thus fewer than three columns never fail, at most six rows never fail with three
columns, and four rows never fail at all. Together with the five-row case this
proves both incomparable size minima. In particular the minimum area is 20, while
the minimum width is three.

\paragraph{Odd windows.}
For any odd $k\ge5$ take rows modulo $k$ and zero triples
\[
                     Z_i=\{i,i+1,i+2\},\qquad i\in\mathbb Z/k\mathbb Z.
\]
A pair is in at most two windows. A matching has at most $(k-1)/2$ pairs and
therefore misses some window. For a column deletion, say window $i$, leave $i+1$
unmatched and take consecutive disjoint pairs in the cyclic list starting at $i+2$
and ending at $i$. All triples not meeting the unmatched row are consecutive in that
list and contain a pair. Of its three incident windows the other two contain the
first or last pair. For a row deletion $i$, pair consecutive rows in the list
$i+1,\ldots,i-1$. Every surviving triple is consecutive there. The affected windows
have only two zeros. Proposition~\ref{prop:triples} gives explicit repairs in both
cases.

\begin{proof}[Conclusion of Theorem~\ref{thm:obstructions}]
The preceding classifications exhaust the Pareto minima. The
path, successor cycle and odd windows have unbounded numbers of
rows and columns. So do the common examples in
Proposition~\ref{prop:cycles}. Any strict reduction of a member
is feasible. A complete list of infeasible patterns must therefore
contain a representative of every size in the corresponding family,
even if pin relaxation is allowed.
\end{proof}

\section{Ordering exceptional events}\label{app:orders}

For few pins of one type, the obstruction in
Section~\ref{sec:mixed} suggests keeping track of the relative
positions of the corresponding events. We first show which
comparisons suffice. Section~\ref{sec:forest} then generates
all necessary comparisons from one forest.

\paragraph{A refinement principle.}
Suppose we have additional necessary tests on the factors with the
following property. If the cells alone are feasible, every passing
closed hierarchy has feasible factors. Test the initial star, then
at any node of arity at least three try unions of pairs of children,
closing, factoring and testing the whole hierarchy each time.
Adopt the first passing closure. Reject if none passes.
Indeed in a binary refinement of an extending witness, contracting
each old child at that node to a leaf leaves a cherry strictly below
the node. Its union passes. Conversely the stated property and
Lemma~\ref{lem:factor} preserve feasibility after \emph{any} success.
Each step adds a clade, so there are $O(N^3)$ trials and the binary
test decides the endpoint.

To prove this property at $H$, restrict a witness for the cells to
its assigned columns and the rows of $H$. In each child block the
binary profile is constant. We must produce one representative
with that profile and all pins of the block. The representative
may use a new placement. As in Lemma~\ref{lem:one}, the common
ancestor has the block's profile. Every change on an arm to an
observation in the block consists of a complete gain and loss.
With mixed pins, taking the ancestor can discard a necessary loss,
while grafting an entire branch can violate a pre-gain pin.
We next specify which changes must stay on the arm.

\subsection{Few post-loss columns}\label{sec:postorder}

\paragraph{Strengthening the cells.}
Call the columns with $P_i\ne\varnothing$ special. For each pair of special columns
guess disjoint losses or a direction $i\le j$ of weak inclusion $B_i\subseteq B_j$.
In the latter case with $S_i\ne\varnothing=S_j$ also guess either $A_i\subseteq B_j$
or $B_j\subseteq A_i$. Both contain $B_i$. Apply the following additions to a fixed
point, rejecting cell conflicts. Supports are never changed.

\begin{enumerate}
\item For disjoint losses put $P_j\setminus S_i$ into $F_i$ and conversely.
\item For $i\le j$ put $P_i$ into $P_j$ and $(S_j\cup F_j)\setminus S_i$ into $F_i$.
In the two extra cases put $S_i$ into $P_j$, or $P_j\setminus S_i$ into $P_i$,
respectively.
\item For an empty support $e$ with $P_e$ meeting $S_l$ and also meeting its
complement, if $S_l\cap F_e=\varnothing$, put all of $S_l$ into $P_e$.
\end{enumerate}
All additions are to special columns. To prove coverage, start with a witnessing
binary hierarchy, use the least gains for nonempty supports and for each special
empty support use the \emph{largest} clade containing $P_e$ and avoiding $F_e$. Such
clades exist along a chain. Guess according to these choices. For disjoint losses a
required post-loss row for one column must stay out of the other gain unless it is
in the other support. For nested losses every exclusion from the larger loss also
excludes that row from the smaller one. The extra comparisons transfer exactly the
indicated required rows. Thus the first two rules preserve the witness, and each
chosen empty-support clade stays maximal as its pre-gain exclusions only increase.
For the last rule, if $S_l$ were not already included, it would cross $B_e$, forcing
$A_l=B_e\cup S_l$. This is a larger available clade avoiding $F_e$, a contradiction.
The same witness thus works throughout. In the reverse direction any solution of any
strengthened instance respects the input.

We now use \emph{least} gains, including for empty supports. The following
implications will hold for canonical pairs in every factor. Use $i\to j$ for the
guessed inclusion except in the extra case $B_j\subseteq A_i$ with $P_j\cap
S_i=\varnothing$, when we use $j\to i$. In this exception $P_i=P_j$. Keep the
disjointness list as well. Only use relations between retained columns.

Here are the invariants after restriction to the columns of a factor, with the rows
of its node, and also after projecting that factor.
\begin{enumerate}
\item Disjointness holds in every solution. Each loss misses the other's required
post-loss set, so neither can contain the other.
\item A directed pair $i\to j$ has $P_i\subseteq P_j$ and $B_i\subseteq B_j$ in
every canonical solution. The losses intersect. If $S_i$ is empty use minimality of
the container of $P_i$. If $S_j$ is nonempty in the ordinary direction, $B_i$ misses
$S_j$ by the added exclusions. Thus $A_j$ meets $B_i$ and contains a support row
outside it, so $B_i\subseteq A_j\setminus S_j$. In the remaining ordinary case $S_i$
is nonempty and $S_j$ empty. A required row of $P_j$ belongs to $S_i$, by the extra
rule or by the nonexceptional intersection test. Thus $B_j$ cannot be inside $B_i$.
This also proves that when a nonempty-support loss and an empty-support loss are
equal the direction cannot go from the former to the latter.
\item The last saturation rule still holds. For surviving columns, all $S$ and $P$
rows are local, supports are unions of children, and a contact or noncontact with a
support is unchanged by replacing children by points. The same observation and the
collision check preserve all the inclusions and exclusions used in the first two
assertions. In particular, an exceptional direction that was reversed continues to
have equal post-loss sets.
\end{enumerate}
These statements concern the strengthened cells. We do not require the algorithm to
construct a witness having all originally guessed comparisons.

\paragraph{Which losses must a row inherit?}
At each factor row $t$, mark the columns in which it has a
post-loss pin. A mark means $t$ must be below that loss in a
canonical solution. Iterate the following rules. Reject a mark
at a pre-gain pin or a one, or a disjoint pair both marked.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item Follow the directed list.
\item From a marked column $i$ with nonempty support mark every
$j$ with $t\notin S_j$ for which $T_j$ meets both $S_i$ and its
complement.
\item From a marked empty-support column $e$ mark every $j$ with
$t\notin S_j$ for which $T_j$ meets both $P_e$ and $F_e$.
\end{enumerate}
The first rule uses the inclusions just proved. For the second,
project rows to the root path of $t$ as in Lemma~\ref{lem:path}.
A gain of $j$ off this path would put all of $T_j$ at a single
projection, impossible in the marked coordinate. Its gain is on
the path and $t$ is a binary zero, so its loss is there too.
For the third rule $A_j$ meets $B_e$ and extends outside it.
Thus $t\in B_e\subseteq A_j$ and $t\notin S_j$.

\begin{lemma}[Projection with ordered losses]\label{lem:post}
For a strengthened instance with feasible cells, every closed
hierarchy passing the collision and mark tests has feasible factors.
\end{lemma}

\begin{proof}
Work in a single factor before contracting the children, with a canonical witness on
its local rows. A block with no post-loss pins can use its lowest common ancestor.
If a block has post-loss pins, the columns with any such pins in the block cannot
contain a disjoint pair by the test. Their required post-loss sets are pairwise
comparable by inclusion. Choose a row $t$ of the block in the smallest one. It
carries every post-loss pin of the block. Run the mark rules on the uncontracted
instance at $t$. All the marks also occur at the projected point, since incidences
and contacts used in the rules persist. In particular \emph{no marked column has a
pre-gain pin anywhere in this block}.

Let $v$ be the lowest common ancestor of the block. The segment from $v$ to $t$
starts and ends with the same binary profile, and every event on it belongs to a
whole pair there. A marked column with no transition on the segment is already post
at $v$. A marked empty support with its pair there simply makes a cut at its loss
clade. Use an inclusion tree, so that equal event sets have a common cut.

Attach distinct observation leaves and group events on equal
clades at a common cut, with gains before losses. At each vertex
of the segment collect all rows projecting there as one attachment,
including at its last vertex the remaining subtree. Partition the
successive positions into maximal runs of equal signals. The signals
are the binary states of marked nonempty-support columns and the
indicators of being below each marked empty-support cut. Keep both
endpoints even if there are no observations there. A nonempty
support with both transitions on the segment has an observed one
projecting between them.

\smallskip
\noindent\emph{Claim.} For each unmarked column $j$ whose pair
changes on the segment, all of $T_j$ projects into a single run.

First consider a marked empty cut $B_e$. If $S_j$ crosses it, minimality of $B_e$
implies that $P_e$ meets $S_j$, since otherwise $P_e$ would be in the strictly
smaller forced loss $B_e\setminus S_j$. If $P_e$ also meets the complement of $S_j$,
saturation forces $S_j\cap F_e\ne\varnothing$ (otherwise $S_j\subseteq P_e$). Rule
(P3) marks $j$. The remaining case $P_e\subseteq S_j$ is excluded by tracing the
first marking of $e$.
\begin{enumerate}
\item $e$ cannot be a seed since $t\notin S_j$. If $e$ was first marked by a contact
rule, that same rule marks $j$ since $T_e=P_e\subseteq T_j$.
\item Follow any preceding chain of empty-support inclusion implications backwards.
Each predecessor has its post-loss set in $S_j$ and loss inside $B_e$. At every
empty-support predecessor the same seed and contact arguments apply. If this reaches
a nonempty marked $i$, then $B_i$ meets $S_j$ at $P_i$, misses part of it since
$S_j$ extends outside $B_e$, and contains $t$ outside $S_j$. Hence $S_j$ crosses
$B_i$. The forced $A_j=B_i\cup S_j$ strictly contains $B_i$. Comparing with $A_i$,
we find $S_j$ meets $S_i$ since either $A_j$ contains $A_i$ or its part outside
$B_i$ is inside $S_i$. Also $P_i\subseteq S_j$ lies outside $S_i$. Rule (P2)
applies. The chain terminates by using first marking times.
\end{enumerate}
If $T_j$ straddles $B_e$ without such a crossing, an empty $j$ would have $B_j$
strictly containing $B_e$, forcing a mark by the list. For a nonempty $j$, $S_j$
cannot contain $B_e$ because it misses $t$. If properly inside, the
strict-containment test keeps $P_j$ inside too. If disjoint, $A_j$ must contain
$B_e$, hence so does $B_j$. This containment forces a mark even for equality by the
second order invariant. This proves constancy across all marked empty cuts.

By (P2) the binary signals are identical at all projections of
$T_j$. Suppose two of them occur in different runs. A signal must
change and return between the first and last. The empty cuts cannot
do this. Thus a marked one interval intervenes in full. Some such
interval is special. Choose the intervening interval whose mark was
first derived, breaking simultaneous ties arbitrarily. If it is nonspecial then $T_i=S_i$ and
only a contact rule could have marked it. The signal of the column that marked it
is constant between our two projections. Otherwise its own complete
interval intervenes, since it has the same value at the endpoints.
This contradicts the contact in (P2), or in (P3) where the two
contact sets are on opposite sides of a cut.

For an intervening special interval $i$, the gain of $j$ is at or
above the first projection of $T_j$. If $S_j\ne\varnothing$, its
one interval starts no later than that projection and cannot
continue through the intervening interval, which contains no
$S_j$ by (P2). Thus the later projection comes from a post-loss
pin. If $S_j=\varnothing$, the cut of $j$ is already at or above
the first projection. In both cases $j$ is special and $B_i$ is
strictly inside $B_j$. Indeed $B_j$ contains the intervening
$S_i$ and reaches the later projection, and the path cuts are
nested. The list then directs $i$ to $j$, contradicting (P1).
This proves the claim.

\smallskip
\noindent\emph{Rebuilding the path.}
Keep the marked path events. At each run attach the rows of that run by using the
old tree restricted to those rows and the events being moved off the path. Assign
each removed pair to the unique run containing its $T_j$, which exists by the claim.
Use its pair intersected with the run, and no events in other runs. Gains on side
branches and losses off the segment of columns active throughout are local to a
single attachment, and are kept by intersection as well. These sets are laminar
within the run. A loss of an active coordinate is entered with state 1 inherited
from $v$. Events above $v$ and all other subtrees stay fixed. This description can
equivalently be implemented by hanging each restricted family below a point of the
surviving path with the run's signals. Every marked nonempty column keeps its binary
state there. Its pins of both types also persist because two occurrences of its
binary zero separated by the one interval cannot lie in the same run. Marked empty
cuts were kept explicitly. For a removed pair, rows outside its run now see zero
before gain, which is allowed since the run contains $T_j$. Thus all original cells
remain feasible.

Place the new representative at the end of the surviving segment. It has the common
profile and all the required post-loss pins. Every possible newly inherited
post-loss state relative to $v$ is marked. Coordinates already post at $v$ had no
pre-gain pin within the block. This gives every required pre-gain pin too. Keep the
new representative in place of the block and repeat. To see why the iteration uses
the same tests, contracting any subcollection of the blocks preserves the stated
inclusions, support contacts and separations, since the final quotient has no
collision. All marks used at an intermediate stage persist in that quotient. Take
canonical pairs again between steps if necessary. This proves extension and the
refinement principle of Section~\ref{sec:factors} applies. In particular, the
procedure never needs to recover the witness used to prove the projection lemma. It
tests the quotient combinatorially and reads its final pairs from the binary
hierarchy.
\end{proof}

\paragraph{One post-loss row.}
No order guesses are needed. Empty supports can be deleted with singleton or empty
pairs. In the block containing the unique post-loss row, every column of the factor
with post-loss pins is seeded at that row. The preceding run argument then works
without the list because there are no marked empty cuts, and any unmarked column has
no post-loss pins, so its one interval lies in a single run. Indeed any intervening
change of a marked binary signal would put support rows of the unmarked column on
both sides of a marked support, triggering (P2). In all other blocks take the common
ancestor. This proves the polynomial slice for $r_P=1$.

\subsection{Few pre-gain columns}\label{sec:preorder}

\paragraph{Strengthening the cells.}
Now special means $F_i\ne\varnothing$. Guess disjointness or one direction of weak
inclusion of the \emph{gain} clades for each special pair. If disjoint, put $T_i$ in
$F_j$ and conversely. For $i\to j$ (gain $i$ inside gain $j$), put $T_i\setminus
S_j$ in $P_j$ and $F_j$ in $F_i$. Iterate, rejecting conflicts. These rules preserve
a branch agreeing with any fixed witness. A disjoint gain misses all of the other
column's required gain rows. For nested gains the larger contains the smaller
column's required rows, and every exclusion from the larger also applies to the
smaller. On a surviving factor, inclusion follows from $T_i\subseteq T_j$ by
minimality of the gains. Disjointness follows from the mutual exclusions for
nonempty gains. Empty gains can be ignored. Support homogeneity and the collision
test preserve the rules under contraction. No pre-gain pins have been added to
nonspecial columns. We keep the original special flags through projection, even if
all local pre-gain pins of a column disappear.

\paragraph{Necessary tests.}
Seed marks by post-loss pins at a quotient row $t$. Apply the following rules to a
fixed point, marking only columns with $t$ outside the support.

\begin{enumerate}[label=\textup{(F\arabic*)}]
\item Follow gain inclusions whenever the target has binary zero at $t$.
\item Apply (P2) for every marked nonempty support.
\item For each marked empty $e$ start $Q_e=P_e$. For every $S_j$ missing $t$ and
meeting $Q_e$, if it meets $F_e$ mark $j$. Otherwise adjoin $S_j$ to $Q_e$.
\end{enumerate}
Reject a marked column with a pre-gain pin at $t$ or a disjoint pair both marked.
Necessity of the first two rules is immediate from inclusion and projection. For the
third, there exists a clade containing $Q_e$ and $t$ and avoiding $F_e$, initially
the gain of $e$. If $S_j$ extends outside it then it crosses that clade, and its
gain consists exactly of their union. When $S_j$ meets $F_e$ this crossing is
obligatory and $t$ is below the loss. When it misses $F_e$ we can enlarge the clade
if needed. This proves the invariant and necessity. In the proof we can use the
least container of the enlarged $Q_e$ because the original canonical gain already
contained $t$.

\begin{lemma}[Projection with ordered gains]\label{lem:pre}
For a strengthened instance with feasible cells the collision and
gain mark tests again suffice for extension of a closed hierarchy.
\end{lemma}

\begin{proof}
We prove the extension property by merging two observations $x,y$ in a single block,
keeping all other observations. Work on the assigned columns and local rows of one
factor. Use a canonical tree and let $v$ be their lowest common ancestor. Work
separately on each nontrivial arm from $v$ to an endpoint $t\in\{x,y\}$. Compute the
marks on the current unmerged data at $t$. They are a subset of the marks at the
corresponding quotient row. Indeed seed pins, all contacts and the support
membership at $t$ persist. In the enlargement rule the tests of $S_j$ against $F_e$
cannot change because every support is homogeneous on each final block. The same
argument applies after any number of intermediate within-block merges.

We normalize each arm so that every gain of a special column still
on it is marked. Other gains may stay on the arm. The distinction
determines which of two branches we can move.

All changes on the arm are complete pairs. Every marked pair changing on the arm
lies wholly there. For a marked empty column changing there, move its cut upwards to
the least clade containing its enlarged $Q_e$. This keeps all pins. It stays on this
arm since each strict enlargement uses a crossing support missing $t$ with a row on
this arm's side of $v$. Its gain cannot be above $v$ as $v$ has the same binary zero
and a descendant in that support. Thus the enlarged cut remains strictly below $v$.
Marked empty columns already post at $v$ need no change. Expanded cuts can be taken
in the original hierarchy simultaneously. For a marked nonempty column retain its
original gain.

If there is a marked special gain on the arm, take the deepest of these marked
special gains after the empty-cut adjustments, calling its clade $D$. Otherwise let
$D$ be the whole child branch of $v$ containing $t$, starting before its first
event. Equal clades are processed together. In the first case the point at which the
suffix begins includes the transition into $D$.

Two facts justify this cut.
\begin{enumerate}
\item Every unmarked special gain on the arm is in $D$, including equality. Before
adjustment any unmarked special strictly above a marked special would have been
marked by the guessed direction, since both endpoints see zero and a strict
containment cannot have the opposite weak direction. The adjustments only enlarge
marked clades. Thus every unmarked special on the arm is below or equal to every
adjusted marked special there.
\item No unmarked support on the arm crosses $D$. For an adjusted empty cut $D$, a
crossing support must meet the enlarged $Q_e$ by minimality, as in the proof of
Lemma~\ref{lem:post}. The rule would have marked it or included it entirely. For
$D=A_g$ of a marked nonempty $g$, a crossing support $S_j$ has $A_j=D\cup S_j$ and
$B_j=D\setminus S_j$. It must meet $S_g$. Otherwise $S_g\subseteq B_j$ and $D\cap
S_j\subseteq B_g$. Both losses contain $t$, but $S_g$ witnesses $B_j\setminus B_g$
and $D\cap S_j$ witnesses $B_g\setminus B_j$. As $S_j$ reaches outside $D$, the
contact with $S_g$ marks $j$. With the default child cut the assertion follows from
the full pairs on that arm.
\end{enumerate}
Consequently unmarked arm columns with supports wholly before the suffix have
completed their pairs before the suffix. They are post on the whole suffix, and are
not special by the first fact. All other unmarked arm columns have their entire $T$
within $D$. For nonempty supports inside $D$ this follows either from the
strict-containment test or from $t\in D\setminus S$. An unmarked empty column on an
arm with a pre-gain pin has its cut inside $D$ by the first fact. An empty support
with no pre-gain pins can use the universal pair if it has post-loss pins, or the
empty pair otherwise. In applying this argument we may retain as special a
previously special empty column whose pre-gain pins disappeared under restriction.

\smallskip
\noindent\emph{Reassembling the suffix.} Keep the marked path events within the
suffix. Partition its attachments by the \emph{binary profile on the marked nonempty
path columns}, combining repeated occurrences of the same profile. Include columns
active upon entering the suffix that lose on this path. The entire $T$ of each
unmarked pair to be removed belongs to a single class by the marking rule. Columns
with a gain on a side branch are already local, as are losses off the path of
inherited ones. For each class put its attachments together at the \emph{last}
occurrence of that profile. Use the original sets intersected with the class for the
removed pairs and side events, as in Lemma~\ref{lem:post}. This is legitimate even
if the class has several old attachments because restriction preserves all their
pairwise inclusions or disjointness. Path columns keep their binary profiles, and
moving forward preserves every post-loss pin. No pre-gain pin on a retained path
transition is lost. Each marked special gain on this arm has already occurred on
entering $D$, or occurs precisely there, so no row of $D$ has such a pre-gain pin.
Any gain above $v$ is inherited unchanged. A removed pair now misses every other
class, preserving pre-gain pins there. A removed pair's own class retains its
previous states. The same reasoning works for an empty marked cut, which is post
everywhere in $D$ if on the arm. Keep a copy of $t$ at the path end, where no
removed coordinate requires a post-loss state, by the seeding rule, and on the kept
ones its states are unchanged. Its old attachment can be discarded. This proves the
objective.

\smallskip
\noindent\emph{Merging the two endpoints.} If both distinct arms retained a special
gain, those two original special gains were disjoint. (The adjustments did not
transfer a gain between the arms.) They had to be guessed disjoint and both marks
persist at the quotient point, contrary to the test. Choose an arm without such a
gain first and perform the graft of Lemma~\ref{lem:one}, moving the other branch
below its endpoint. All changes inherited by the moved branch are in columns with no
pre-gain pin. Post-loss pins persist, and the deeper endpoint now serves both rows.
For comparable placements use the deeper endpoint after normalization. Its extra
post states on special coordinates are marked there, so the quotient test excludes a
pre-gain pin on either merged row in each such coordinate. In the graft case the
same test covers the retained special changes on the second arm. Coordinates already
post at $v$ were post at both original rows. Thus every pre-gain pin of the merged
row is respected. Take canonical pairs again and repeat. This proves extension.
\end{proof}

\paragraph{One pre-gain row.}
There is a direct variant with no order guesses. If the unique pre-gain row $f$ is
not one of two rows to be merged, graft in the direction that moves a branch not
containing $f$. In the comparable case simply keep the deeper observation. When $f$
is one of the two rows, no marked special column at either endpoint is allowed by
the quotient test, because all local pre-gain pins are at $f$. Use the default cut
on each arm and the last-occurrence construction above. All pairs changing on that
arm are inside the default cut. Every unmarked special pair moves off the path. This
needs neither order comparisons nor an adjusted cut. The graft now preserves all
pins. This proves the polynomial slice for $r_F=1$.

\subsection{Generating the comparisons}\label{sec:forest}

Choosing comparisons independently can give $2^{\Theta(k^2)}$
branches for $k$ special columns. The event clades in a witness
have a common inclusion order. We can enumerate this
order at the cost of choosing one parent per event.

For a fixed branch run the refinement procedure at the start of
Appendix~\ref{app:orders} on the strengthened cells with the
appropriate mark test. Accept the first successful branch. Every fixed point uses
only monotone additions of cell requirements, marks or elements of $Q_e$. With
direct vector scans a pass over all ordered column pairs costs $O(N^3)$ and there
are $O(N^2)$ growing passes plus a last pass. For each hierarchy trial even
recomputing this bound at every point of every factor costs $O(N^7)$, since there
are at most $O(N)$ nodes each with at most $N$ children. Thus
$O(N^{10})$ time and $O(N^3)$ space per branch suffice, including
reconstruction. The single-row algorithms use just one branch.

\begin{proposition}[Inclusion forests]\label{prop:forest-bound}
Each of $k_P,k_F,p_P,p_F$, taken separately as $k$, admits a
deterministic constructive $2^{O(k\log(k+2))}N^{O(1)}$ algorithm.
\end{proposition}
\begin{proof}
Delete columns with $S_i\cup P_i=\varnothing$, using the empty pair.
For the gain-order algorithm of Section~\ref{sec:preorder}, mark one gain for each
special column. For the loss-order algorithm of Section~\ref{sec:postorder}, mark each
special loss and also the gain of each special column with nonempty
support. All marked sets are nonempty. There are $l\le k_F$ or
$l\le 2k_P$ marks, respectively. Use exactly the witness choices in
the coverage arguments of those sections, including the largest
admissible clade for each special empty support in the latter argument.

Link each distinct marked set to its least strict marked superset
when one exists. This gives a forest since the strict containers
of a nonempty set form a chain. Replace a node
bearing several marks by a chain in fixed label order, attaching its
old children below the last mark. In this forest, incomparable marks
give disjoint sets, and a descendant gives a weak subset of its
ancestor. Enumerate parent maps on the $l$ marks with an extra dummy
root, discarding cyclic maps. There are at most $(l+1)^l$ maps, with
one empty map if $l=0$.

For gain orders read the relations directly. For loss orders compare
loss marks. When a loss of a nonempty support $i$ is below the loss
of an empty support $j$, compare the gain of $i$ with the loss of $j$.
In a witnessing forest both are ancestors of the loss of $i$, hence
comparable, and their order supplies the extra choice. Reject maps
violating this requirement or the gain-before-loss relation for a
single column. Ties in the witness cause no difficulty because the
rules use weak inclusions in either direction. This enumeration
therefore includes a branch preserving any given witness. For every
map run the same strengthening, tests and reconstruction as in the
fixed-branch algorithm. A successful branch still certifies the input.
The returned tree need only satisfy the strengthened cells.
With $l\le 2k$ the enumeration costs at most
$(2k+1)^{2k}=2^{O(k\log(k+2))}$ times a polynomial.
The total-cell bounds follow from $k_P\le p_P$ and $k_F\le p_F$.
\end{proof}

\paragraph{Why the tests stop at one row.}
The following examples refute the direct use of the single-row
tests at two rows. They do not decide either two-row slice.
In the table the columns are written as $(S,P,F)$ and the
certificate lists the corresponding pairs $(A,B)$ in order.
\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Restriction & Proposed clade & Columns and a certificate before the proposal\\
\midrule
$r_P=2$ & $12$ & $(4,2,3),\ (35,1,4),\ (\varnothing,2,45)$\\
 & & $(24,2),\ (135,1),\ (2,2)$\\
\addlinespace
$r_F=2$ & $25$ & $(1,34,2),\ (\varnothing,35,1),\ (\varnothing,34,\varnothing)$\\
 & & $(1345,345),\ (345,345),\ (12345,12345)$\\
\bottomrule
\end{tabular}
\end{center}

With $12$ prescribed, both gains in the first two columns must
contain it. The first contains $4$, excluded by the second, and
the second contains $3$, excluded by the first. Yet after disposing
of the empty support by its singleton pair, neither projected
support meets the other column's $T$. Both marks at the merged
point pass (P2), and there is no comparison list.

With $25$ prescribed, the first gain cannot contain $5$, since it
contains $1$ but misses $2$. The second gain contains $5$ and
misses $1$. Both contain $3$, impossible. At the merged point only
the second column is seeded. Its post-loss set misses support $1$,
so (F3) cannot mark the first column. At all other post-loss rows
there is no pre-gain pin. The test without the comparison list
accepts this merge.

Thus the complexity for a fixed $r_P\ge2$ or $r_F\ge2$ remains open
here. The order algorithms count columns, which can be numerous
even with just two pinned rows.

\section{Bounds by columns and incidence structure}\label{app:bounds}

\subsection{Single-exponential time in the number of columns}\label{sec:columns}

\begin{proposition}[Column bound]\label{prop:column-weight}
The spanning-gain algorithm of Section~\ref{sec:pieces} takes $O(2^mN^{12})$ time and
$O(N^5)$ space.
\end{proposition}
\begin{proof}
Give a call on $r\ge2$ rows and $d$ remaining columns weight
$(r-1)2^d$. In a hierarchy the sum of arities minus one per internal
node is $r-1$, by counting edges. Proper component splits therefore
do not increase weight. Treat singletons locally.

In a support component with at least two distinct maximal supports,
each maximal support $S$ has an intersecting maximal neighbor $T$.
Unless the covering shortcut applies, the prescribed loss
$W\setminus S$ crosses $T$. Thus each trial loses at least two
columns in every outside factor, one committed and another forced.

If no component covers $W$, a component $C$ contributes at most
two charged trials by Lemma~\ref{lem:endpoints}. If there is only one
maximal support in $C$, it contributes at most one trial, dropping
at least one column. Collapsing the remainder to a leaf bounds
the sum of outside arity excesses by $|C|$ per trial. Either way
the total outside weight for $C$ is at most $2^d|C|/2$.
Sum over the disjoint components. At most one remainder is pursued,
with at most $r-1$ rows and at most $d-1$ columns. The total
child weight is at most
\[
                 2^d\left(\frac r2+\frac{r-2}2\right)=(r-1)2^d.
\]
This counts failed trials as well.

If a component covers $W$, there is no remainder. The shortcut
gives at most two trials, each losing a column. Otherwise there
are at most three by Lemma~\ref{lem:endpoints}, each losing at least two
columns since a single proper support cannot cover $W$. The weight
ratio is therefore at most $2/2$ or $3/4$, respectively.
Every descent loses a row or a column without increasing either,
so depth is $O(N)$. At each depth total weight is at most
$(n-1)2^m$ for $n\ge2$. Each call examines at most $m$ trials,
each using the polynomial tests of Section~\ref{sec:pieces} and at most $2n$
factors, so $O(N^{10})$ local time suffices. Depth-first
evaluation stores one trial and its returned pairs per frame,
using $O(N^4)$ words for explicit vectors and factor data.
Summing over depths proves both bounds.
\end{proof}

\subsection{Excluding a balanced biclique}\label{sec:biclique}

Suppose the support incidence graph excludes $K_{b,b}$, $b\ge1$.
This property passes to factors. Choose one original representative
per child, since every surviving support is homogeneous on that child.
We show first that large factors cannot persist through many
successive choices, then bound how often those choices are recomputed.

\paragraph{Depth.}
For every call on an outside factor, associate to it the column
in Lemma~\ref{lem:pay} that covers all but at most one child.
This column disappears from the call. Along a path of $j$ such
calls all but at most $j$ current rows have original representatives
in every one of the $j$ associated supports. Indeed each new
projection adds at most one exceptional child, besides children
containing previous exceptions. Ordinary restrictions cannot add
exceptions. The columns are distinct, so after $b$ such calls
there are fewer than $2b$ rows. A recursive call after dropping
a support covering the whole remaining piece has the same property
with no new exception.

\paragraph{Why sharing is necessary.}
The depth bound alone would still allow a polynomial factor at
each level. In particular the same support component can be tried
with a long sequence of smaller complements. We give a schedule
that charges its recursive work once for that sequence.

An invocation accepts repeated queries on the same rows and columns.
One distinguished row $z$, if present, has no ones. The only permitted
changes are deletions of pre-gain pins at $z$. A static invocation
has one query and needs no added row. There are at most $m+1$
distinct queries. Return the stored answer for a repeat and retain a
positive certificate permanently. After a failure retain the already
solved pieces and resume with the unsolved ones. A disjoint split
and any completed removal with a remainder remain valid. The
earlier pairs still work, and every solution after relaxation must
restrict to a solution on the remainder. A column dropped by using
the entire current piece still works. Failure in a piece missing
$z$ is permanent.

Within one invocation, ordinary splits and accepted removals
with remainders stay at its level. Calls on outside factors start
a new level. The following conventions specify the other changes
of level and the data shared by queries.

\smallskip
\noindent\emph{Keeping the support components fixed.}
When a universal support is deleted from a piece, restart on that
piece without its column at the next level. Do the same on a
remainder if a column with support equal to that remainder was
resolved above it because it had post-loss pins outside. Associate
the restart to that deleted column. Every row of the new problem
is covered by it.

Between restarts, splitting by $T_i$ never cuts a support. At a
noncovering removal with remainder $V$, a nonempty support strictly
inside $V$ must keep all its post-loss pins there by~\eqref{eq:pin}.
The equality case is covered by the restart convention. Dropping
pin-free singletons or trivial empty columns changes no nontrivial
support component. Thus the remaining components persist intact
until removed. A piece still containing a distinguished zero row
cannot have a covering support component.

\smallskip
\noindent\emph{Contracting the complement before closure.}
For a trial on a noncovering component $C$ contract
$V=W\setminus C$ to one point $z_C$. Keep the supports in $C$
and the empty-support columns whose post-loss pins meet $C$.
Project all outside pins of these columns to $z_C$, checking for
collisions. An empty column with no local pre-gain pin may remain
as a vacuous constraint. A nonempty support strictly inside $V$
with a post-loss pin in $C$ forbids this trial. If a support
\emph{equals} $V$ and has such a pin, include the column with
support $\{z_C\}$. Other columns confined to $V$ are left for the
remainder.

This contraction is exact for the outside problem. The chain in
Lemma~\ref{lem:pay} requires $V$. Each retained gain meets $C$
and thus contains or misses all of $V$. Its loss has the same
all-or-none property since the support contains or misses $V$.
Conversely expand the contracted point around any solution inside
$V$. Prescribe the chosen spanning loss on this smaller instance
and compute its closure, unpinned test and outside factors.
The endpoint argument applies with $z_C$ as the missing row for
the maximal supports in $C$. For the counting argument a child
representing $V$ may use any row of $V$. In particular the
support responsible for an outside factor still covers all but
at most one child.

\smallskip
\noindent\emph{What changes when the complement shrinks.}
Fix a surviving $C$. In successive ordinary contexts its complement
only shrinks. Except for the equality case just described, the
columns on $C\cup\{z_C\}$ can be kept fixed up to deletions of
pre-gain pins at $z_C$. A supported column in $C$ cannot lose an
outside post-loss requirement by the preceding strict-containment
argument. If an empty column with posts in $C$ loses an outside
post, it can have no remaining local pre-gain pin. Indeed a
component split cannot separate its active post-loss hyperedge, and
a previous removal spanning these posts had to include the entire
current remainder in its gain. The column is now vacuous, so its
old outside post can be retained with all pre-gain pins cleared.
Pre-gain indicators inside $C$ were already absent in that case.
All other outside pre-gain indicators can only decrease.

The exceptional context, a support equal to $V$ with a post-loss
pin in $C$, is static and can occur only once for this $C$. The
complement is then precisely one other support component and there
is no zero row. Neither component can shrink internally before a
restart. A split separating them ends the context. In particular
it cannot arise in a piece containing the distinguished zero row.
Use fresh static calls for this context.

\smallskip
\noindent\emph{Passing the changes to the next level.}
For a fixed first support choose a fixed copy as soon as it is
eligible. Eligibility only improves, and all eligible copies admit
the same spanning pair. Before eligibility no descendant work is
needed. Resolve that copy directly and keep its other copies pending.
Generate the clades forced by crossings independently of pre-gain
exclusions and check those exclusions at each query. The generated
clades, unpinned test, and locations of factors now depend only on
supports and post-loss pins. Assign empty columns by their post-loss sets
even if vacuous, disposing of singleton requirements directly.
A vacuous column can remain in its original factor. Test for
collisions again before each child query.

If a factor contains $z_C$, the child containing it has no one in
any assigned column by homogeneity. Thus this factor too receives
only pre-gain deletions at a single zero row. Factors missing the
point are static. Store one incremental invocation per factor of
this trial. A covering piece is itself static. At the size cutoff,
recompute the row dynamic program on each strict update. These
rules prove correctness by induction on the remaining levels.
Each resumed computation is the ordinary algorithm with earlier
decisions that still give valid certificates around the unsolved
pieces.

\begin{theorem}[Incidence bound]\label{thm:incidence-weight}
If the support incidence graph excludes $K_{b,b}$, the schedule
of Section~\ref{sec:biclique} takes $O(99^b N^{15})$ time and space. In particular
either incidence treewidth $w$ gives $2^{O(w)}N^{O(1)}$ time.
A maximum row degree $d$ in either incidence graph gives
$2^{O(d)}N^{O(1)}$ time. The algorithm need not know the parameter.
Under ETH the dependence on $w$ is optimal up to constants in the
exponent by Section~\ref{sec:slices}.
\end{theorem}
\begin{proof}
Give
each invocation on $r\ge2$ rows weight $r-1$. In noncovering
pieces each original support component $C$ has at most two
charged choices in each of its ordinary and exceptional contexts.
To count over the entire sequence, keep the fixed ground set
$C\cup\{z_C\}$. A charged trial at any time gives an unpinned
witness on this set for the maximal supports of $C$, displaying
the complement of the chosen support. Indeed, retain any one row
of the current nonempty complement, rename it $z_C$, and forget
all columns outside $C$. The maximal supports in $C$ are unchanged
until removal or restart. Thus Lemma~\ref{lem:endpoints} bounds
the union of the choices over time, even if the witnesses differ.
Each choice uses one set of outside invocations per context,
of total weight at most $|C|$ by collapsing the complement to one
leaf. The total weight passed to outside invocations is at most
$\sum_C 4|C|\le4r\le8(r-1)$.

The static covering pieces and universal restarts are disjoint
leaves of the ordinary process, of combined weight at most $r-1$.
A restart passes its weight once. In a covering piece the shortcut
uses at most two trials, and otherwise Lemma~\ref{lem:endpoints} permits
at most three charged trials. The arity sum bounds the weight
passed by each. Thus these leaves contribute at most $3(r-1)$.
Together the next level has weight at most $11$ times the present
one, independent of $b$.

By Lemma~\ref{lem:pay} and the representative argument of Section~\ref{sec:biclique},
each descent has a distinct discarded support covering all but
at most one current representative. After $b$ descents at least
$r-b$ of the current $r$ representatives belong to all $b$ supports.
Thus $r<2b$ at that depth. Cutting off at $r\le 2j$ after $j$
descents ensures depth at most $b$ and at most $2b$ rows per
cutoff. The sum of level weights is $O(11^b N)$. Each invocation
has at most $m+1$ distinct queries, scanning $O(N)$ pieces,
$O(N)$ trials and $O(N)$ factors per update. With the closure
and feasibility tests, $O(N^{12})$ local time suffices.
At a cutoff, each update costs $O(3^{2b}N^3)$ by Section~\ref{sec:rowdp}.
Since $11^b3^{2b}=99^b$, the stated bound follows, also for
space by charging each stored word to its creation. The
substitutions $b=w+1$ and $b=d+1$ use the minor and degree
arguments below.
\end{proof}

\paragraph{Degree and treewidth.}
If the support incidence treewidth is $w$, take $b=w+1$. To verify the implication,
in a tree decomposition the bags containing a vertex form a nonempty connected
subtree and adjacent vertices have intersecting subtrees. Contracting an edge
preserves the width bound by replacing its endpoints by their union in the bags. To
see why a clique requires one common bag, root the decomposition tree and choose the
deepest of the topmost points of its vertex subtrees. Pairwise intersection puts
that point in each other subtree. Contracting $b-1$ independent edges of $K_{b,b}$
leaves a clique of order $b+1$. This proves the exclusion and applies to either
incidence convention by deleting unwanted edges. Maximum row support degree $d$
excludes $K_{d+1,d+1}$ directly. Thus any constant bound on total nonfree entries
per row suffices for polynomial time. Substitution gives $2^{O(w)}N^{O(1)}$
time for either treewidth. This proves Theorem~\ref{thm:atlas}.

\section{Finite checks}\label{sec:checks}

The supplementary material includes two runners and their results.
The first runs four suites on certificates, unrooted trees, one-sided
pins and mixed pins. The second tests the interval algorithm, the
inclusion forests and the trial bounds, and includes a separate
clade-extension check. The proofs of the general results and of
the word-RAM bounds are analytic. Table~\ref{tab:checks} gives
selected counts.

\begin{table}[!ht]
\centering
\caption{Finite checks. Counts are per indicated algorithm or
construction. Suites overlap. Closure success means that the
propagation tests passed.}\label{tab:checks}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Module & Comparison & Cases & Yes & No\\
\midrule
Core & Unrooted decision and extension & 104,768 & 27,052 & 77,716\\
 & Pre-gain only & 12,774 & 8,719 & 4,055\\
 & Post-loss only & 12,774 & 7,413 & 5,361\\
 & Post-loss splitting on fixed trees & 2,614,946 & 218,138 & 2,396,808\\
 & Mixed search & 3,000 & 1,921 & 1,079\\
 & Closure versus full scans & 176,708 & 37,677 & 139,031\\
 & Row compression & 8,722 & 5,315 & 3,407\\
 & Cycles, direct enumeration & 81 & 75 & 6\\
 & Cycles, construction & 210 & 197 & 13\\
 & Each of three reductions & 182 & 178 & 4\\
 & Fixed signs and path positions & 128 & 38 & 90\\
\addlinespace
Unrooted & Dense versus topology index & 1,219,494 & 147,690 & 1,071,804\\
 & Sparse triples, five rows & 1,024 & 476 & 548\\
 & Sparse triples, six rows & 1,048,576 & 52,276 & 996,300\\
\addlinespace
One-sided & Each algorithm, pre-gain & 22,850 & 19,500 & 3,350\\
 & Each algorithm, post-loss & 22,850 & 18,021 & 4,829\\
\addlinespace
Mixed & Each unrestricted solver & 107,660 & 102,685 & 4,975\\
 & Gain orders & 106,573 & 102,367 & 4,206\\
 & Loss orders & 106,555 & 102,344 & 4,211\\
 & Single pre-gain row & 81,808 & 80,857 & 951\\
 & Single post-loss row & 45,593 & 45,128 & 465\\
 & Additional incremental queries & 3,910 & 2,330 & 1,580\\
 & Each of two one-pin constructions & 139 & 136 & 3\\
\addlinespace
Supplement & Single-clade extensions & 243,766 & 124,965 & 118,801\\
 & Additional one-sided comparisons & 9,000 & 7,230 & 1,770\\
 & Inclusion forests & 3,000 & 2,739 & 261\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Topology oracles and the core.}
A labeled binary leaf tree can be enumerated by attaching the
last leaf at each edge in turn. Deletion and suppression invert
the step. The unrooted oracle tries all vertex bits and counts
components as vertices minus edges in the two induced forests.
For directed trees an extra leaf supplies a root stem. The oracle
tries legal event placements, including missing events and both
events on one edge. Intersecting topology indices for columns and
prescriptions gives an independent decision test. The binary
refinements above justify these finite search spaces. Accepted
trees are replayed against the observations.

\paragraph{Unrooted and one-sided comparisons.}
The dense unrooted tests replay both full and contracted trees.
The sparse suite compares all triple families on five and six rows
with partial matchings. Three one-sided implementations and the
outgroup implementation use the same 45,700 inputs. Only the last
uses the two-interval order, first indices and component counts
together. Its additional tests include 9,000 topology comparisons,
540 planted instances and 24 structured cases. Direct recounting
checks the post-loss index in 7,006 snapshots on repeated inputs.
The obstruction tests enumerate the stated minima and check single
repairs in the infinite families.

\paragraph{Mixed algorithms.}
The row dynamic program, hierarchy recursion, incremental incidence
algorithm and an independent search on event-set bounds are compared
on the same unrestricted suite. Through five rows the tests cover
single columns, 20,348 ordered column-pair orbits under row
permutation and a representative of each of 83,552 reachable
intersections of topology masks. This exhausts mask states.
Different lists giving the same mask need not all be tested.
There are 2,394 further cases through seven rows. In the first runner, order tests use
at most three exceptional columns of the relevant type. In each
one-pin construction, 721 assignment and selector trees and the
136 positive search witnesses are decoded. The guarded witnesses
are also restricted to reference copies.

\paragraph{Additional checks.}
On feasible branches with four to six rows the single-clade test
compares individual extensions with topology masks. Another oracle
enumerates rooted binary trees by recursive bipartitions. With this
oracle the tests include 5,930 instances in each of the unrooted,
one-sided and mixed categories, and 143,533 clade queries conditional
on sampled branches. The forest test checks laminar tuples with ties
on four rows through five labels. The 3,000 end-to-end forest tests
use at most two exceptional post-loss columns or three exceptional
pre-gain columns, respectively. For Lemma~\ref{lem:endpoints} the
tests enumerate all 7,767 antichains of nonempty proper supports on
two through five rows, including the empty families, and sample 6,300
further families. They allow any trial whose complement can be
displayed after forgetting the pins, a superset of the charged trials.

\FloatBarrier

\end{document}